\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,longtable,array,enumitem,microtype,xcolor,tikz}
\usepackage[title]{appendix}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{bookmark}

\hypersetup{
  pdfauthor={Peter Graham},
  pdftitle={Dimension four is the sharp phase-volume threshold for five-body Newtonian asymptotic velocities}
}

\title{Dimension four is the sharp phase-volume threshold\\ for five-body Newtonian asymptotic velocities}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{January 3, 2027}

\ExplSyntaxOn
\cs_new_eq:NN \OriginalMonospace \texttt
\RenewDocumentCommand\texttt{m}
  {\group_begin:
   \tl_set:Nn \l_tmpa_tl {#1}
   \tl_replace_all:Nnn \l_tmpa_tl {.} {.\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {=} {=\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {/} {/\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {\_} {\_\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {DimFour} {DimFour\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Sphere} {Sphere\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Exception} {Exception\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Order} {Order\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Harbor} {Harbor\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Sail} {Sail\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Ceiling} {Ceiling\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Patrol} {Patrol\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Taken} {Taken\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Crowd} {Crowd\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Mast} {Mast\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Pilot} {Pilot\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Launch} {Launch\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Twin} {Twin\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Axial} {Axial\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Slug} {Slug\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Cruise} {Cruise\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Fixed} {Fixed\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Late} {Late\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Reject} {Reject\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Plume} {Plume\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {End} {End\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Fast} {Fast\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Only} {Only\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Long} {Long\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Confluence} {Confluence\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Forecast} {Forecast\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Impossible} {Impossible\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Obstruction} {Obstruction\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Exterior} {Exterior\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Velocities} {Velocities\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {Terminate} {Terminate\allowbreak}
   \tl_replace_all:Nnn \l_tmpa_tl {AE} {\allowbreak AE}
   \OriginalMonospace{\tl_use:N \l_tmpa_tl}
   \group_end:}
\ExplSyntaxOff

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\pf}{pf}

\newcommand{\leanmods}[1]{%
  \par\noindent{\raggedright\emph{Lean modules:} #1\par}\smallskip
}

\begin{document}
\maketitle

\begin{abstract}
For any five positive masses in four-dimensional Euclidean space interacting by the Newtonian inverse-distance potential, almost every initial state in phase space yields a unique global collision-free solution whose limiting mean velocities $v_i^+ = \lim_{t \to +\infty} q_i(t)/t$ and $v_i^- = \lim_{t \to -\infty} q_i(t)/t$ exist in both time directions.
Combined with positive-volume superhyperbolic escape for five or more bodies in dimensions two and three established by OpenAI and almost-everywhere asymptotic velocities in dimensions five and above from a companion paper of the author, this identifies dimension four as the sharp dimensional threshold for five Newtonian bodies.
Motivated by our scaling heuristic indicating that the five-dimensional transverse volume bound loses decay at $d = 4$, we use the Pfaffian to keep generic angular-momentum bivectors away from simple bivectors, transport angular momentum across successive encounters, and prove that trajectories not confined near a fixed line accelerate faster than every power of the logarithm of the radius, closing the off-axis regime unconditionally.
Moreover, signed gravitational impulses and continuation estimates rule out separated escapes along a fixed line, while phase-volume bounds and velocity-corrected encounter estimates eliminate clustered escapes.
Building on Knauf, Tanaka, and earlier work of the author, the four-dimensional theorem and its reductions are \href{https://github.com/6/clank-lab/tree/nbody-five-velocity-four-v2/results/nbody-five-velocity-four/lean}{proved in Lean}.

This work has not yet been reviewed by experts.
The proofs, the Lean formalization and the text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}\label{sec:intro}

Fix five positive masses $m_1,\dots,m_5 > 0$ in $\R^4$.
On the collision-free phase space $\mathcal{P} = \{(q,p) \in (\R^4)^5 \times (\R^4)^5 : q_i \ne q_j \text{ for } i \ne j\}$, consider the classical Newtonian Hamiltonian
\begin{equation}\label{eq:hamiltonian}
  \mathcal{H}(q,p) = \sum_{i=1}^5 \frac{|p_i|^2}{2m_i} - \sum_{1 \le i < j \le 5} \frac{m_i m_j}{|q_i - q_j|},
\end{equation}
whose equations of motion are $\dot{q}_i = p_i / m_i$ and
\begin{equation}\label{eq:newton}
  \ddot{q}_i = \sum_{j \ne i} m_j \frac{q_j - q_i}{|q_j - q_i|^3} \qquad (1 \le i \le 5).
\end{equation}
For a global collision-free solution $t \mapsto (q(t), p(t))$, the \emph{asymptotic velocity} (or limiting mean velocity) of body $i$ exists in the forward (respectively backward) time direction if the limit
\begin{equation}\label{eq:asymp-vel}
  v_i^+ = \lim_{t \to +\infty} \frac{q_i(t)}{t}
  \qquad\text{(respectively } v_i^- = \lim_{t \to -\infty} \frac{q_i(t)}{t}\text{)}
\end{equation}
exists as a finite vector in $\R^4$.
By the final-evolution classification of Marchal and Saari~\cite{MS} and Knauf~\cite{Knauf}, failure of \eqref{eq:asymp-vel} along a complete orbit corresponds to superhyperbolic growth $\diam(q(t))/t \to \infty$, where $\diam(q) = \max_{i,j}|q_i - q_j|$.

Throughout this paper, \emph{almost every} refers to Lebesgue measure on the full 40-dimensional position--momentum phase space $(\R^4)^5 \times (\R^4)^5$ (equivalently position--velocity space via $p_i = m_i v_i$), with the exceptional null set permitted to depend on the masses.
The forward and backward limiting mean velocities $v_i^+$ and $v_i^-$ may differ.
Theorems~\ref{thm:main} and~\ref{thm:newton} establish convergence of the limiting mean velocities $q_i(t)/t$ in full 40-dimensional phase space; we make no claim about instantaneous velocities $\dot{q}_i(t)$, which need not converge when a bound pair survives~\cite[Section~1.1]{OpenAI}.

\subsection{The five-body dimensional transition}

Across body counts $N$ and spatial dimensions $d \ge 2$, almost-everywhere long-time Newtonian behavior now forms a complete phase-volume picture for five bodies:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \textbf{Up to four bodies ($N \le 4$, all $d \ge 2$).}
  For $N \le 3$, Saari~\cite{Saari73}, Marchal and Saari~\cite{MS}, Knauf~\cite[Theorem~2.6]{Knauf}, and Fleischer and Knauf~\cite{FK} establish almost-everywhere global motion and asymptotic velocities in all dimensions $d \ge 2$.
  For $N = 4$, Saari~\cite{Saari77} proved almost-everywhere global existence in $d \in \{2, 3\}$; Knauf~\cite{Knauf} (together with~\cite[Theorem~2.5]{FK} for collision nullity) proved almost-everywhere completeness and asymptotic velocities for $N = 4$ in $d \ge 3$ on every energy surface for homogeneous potentials $1/r^\alpha$ ($0 < \alpha < 2$), while OpenAI~\cite[Theorem~1.1(ii)]{OpenAI} established almost-everywhere asymptotic velocities for $2 \le N \le 4$ in $d \in \{2, 3\}$ across full, centered, energy, and regular joint volumes.

  \item \textbf{Five bodies in low dimensions ($N = 5$, $d = 2, 3$).}
  Global collision-free motion holds almost everywhere for $N = 5$ in $d = 2, 3$ by Tanaka~\cite{Tanaka} (in $d = 3$) and OpenAI~\cite[Theorem~1.1(i)]{OpenAI} (in $d = 2, 3$).
  However, OpenAI~\cite{OpenAI} proved that for every $N \ge 5$ in $d \in \{2, 3\}$, complete superhyperbolic escape occurs on a set of positive phase volume (Theorem~1.1(ii), with $\diam(q(t))/t \to \infty$ as $t \to +\infty$) and in fact on a set of infinite phase volume for prescribed two-sided interior algebraic growth powers (Theorem~B, e.g.\ $\diam(q(t)) \asymp |t|^\gamma$ as $t \to \pm\infty$).
  Combining OpenAI's Theorems~1.1, A, and B with an unconditional empty-interior theorem for all $N, d \ge 2$, Chen~\cite[Theorem~1.1 and Proposition~4.1]{Chen} instantiates Theorem~B (at $\gamma = 11/10$ for $N \ge 5$) to exhibit infinite-volume escape sets with empty interior.

  \item \textbf{Five bodies in high dimensions ($N = 5$, $d \ge 5$).}
  In a companion paper~\cite{GrahamVel}, the author proved almost-everywhere global collision-free motion and finite limiting mean velocities \eqref{eq:asymp-vel} in full phase space for all $N \ge 3$ in dimensions $d \ge 2N - 4$ (starting at $d = 6$ for $N = 5$) and, via a separate five-body passage-counting argument, for $N = 5$ in dimension $d = 5$.

  \item \textbf{The sharp threshold ($N = 5$, $d = 4$, this paper).}
  Dimension four is the sole intermediate dimension for five Newtonian bodies.
  Almost-everywhere global completeness for $N = 5$ in $d = 4$ is already proved in~\cite[Corollary~1]{GrahamFive}.
  Theorems~\ref{thm:main} and~\ref{thm:newton} establish full-measure convergence of $q_i(t)/t$ in both time directions in $d = 4$.
  Together with OpenAI's positive-volume superhyperbolic escape for $N \ge 5$ in $d \in \{2, 3\}$~\cite[Theorem~1.1(ii)]{OpenAI} and the companion $d = 5$ and $d \ge 2N - 4$ theorems~\cite{GrahamVel}, this fixes $d = 4$ as the sharp phase-volume dimensional threshold for five-body asymptotic velocities across all positive masses.
\end{enumerate}

Figure~\ref{fig:transition} and Table~\ref{tab:landscape} summarize this five-body transition within the surrounding $(N,d)$ landscape.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, minimum height=1.25cm, minimum width=2.85cm,
              align=center, font=\small},
  >=Stealth
]
  \node[box, fill=red!8, draw=red!55!black] (d23) at (0,0)
    {\textbf{$d = 2, 3$}\\Pos.\ vol.\ superhyp.\\escape~\cite{OpenAI}};
  \node[box, fill=blue!12, draw=blue!70!black, line width=1pt] (d4) at (3.65,0)
    {\textbf{$d = 4$ (this paper)}\\A.e.\ asymp.\ vel.\\(Theorems~\ref{thm:main}--\ref{thm:newton})};
  \node[box, fill=blue!7, draw=blue!55!black] (d5) at (7.3,0)
    {\textbf{$d = 5$}\\A.e.\ asymp.\ vel.\\(passage count)~\cite{GrahamVel}};
  \node[box, fill=green!7, draw=green!45!black] (d6) at (10.95,0)
    {\textbf{$d \ge 6$}\\A.e.\ asymp.\ vel.\\(rank $d \ge 2N-4$)~\cite{GrahamVel}};

  \draw[->, thick, gray!70!black] (d23.east) -- (d4.west);
  \draw[->, thick, gray!70!black] (d4.east) -- (d5.west);
  \draw[->, thick, gray!70!black] (d5.east) -- (d6.west);

  \node[font=\footnotesize\itshape, text=blue!70!black, below=4pt of d4]
    {Sharp five-body dimensional threshold};
  \node[font=\footnotesize, text=gray!60!black, above=5pt of d23]
    {Global a.e.~\cite{Tanaka,OpenAI}};
  \node[font=\footnotesize, text=gray!60!black, above=5pt of d4]
    {Global a.e.~\cite{GrahamFive}};
  \node[font=\footnotesize, text=gray!60!black, above=5pt of d5]
    {Global a.e.~\cite{GrahamFive}};
  \node[font=\footnotesize, text=gray!60!black, above=5pt of d6]
    {Global a.e.~\cite{GrahamFive,GrahamRank}};
\end{tikzpicture}
\caption{The five-body ($N = 5$) phase-volume transition for asymptotic velocities as a function of spatial dimension $d$, for arbitrary fixed positive masses under the Newtonian $1/r$ potential. Global collision-free motion holds almost everywhere for every $d \ge 2$; asymptotic velocities fail on positive phase volume in $d = 2, 3$~\cite{OpenAI} and hold almost everywhere for $d \ge 5$~\cite{GrahamVel}, with $d = 4$ settled by Theorems~\ref{thm:main} and~\ref{thm:newton}.}
\label{fig:transition}
\end{figure}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{6.8cm}@{}}
\toprule
Bodies $N$ & Dim.\ $d$ & Global completeness (a.e.) & Asymptotic velocities $q_i(t)/t \to v_i^\pm$ (a.e.) \\
\midrule
$N \le 3$ & $d \ge 2$ & Holds~\cite{Saari73,FK} & Holds~\cite{MS,FK,Knauf} \\
$N = 4$ & $d = 2$ & Holds~\cite{Saari77,OpenAI} & Holds~\cite{OpenAI} \\
$N = 4$ & $d \ge 3$ & Holds~\cite{FK,Knauf} ($d=3$~\cite{Saari77}) & Holds (energy surfaces~\cite{Knauf}; $d=3$~\cite{OpenAI,BoraFour}) \\
\midrule
$N = 5$ & $d = 2, 3$ & Holds ($d=3$~\cite{Tanaka}; $d=2,3$~\cite{OpenAI}) & \textbf{Fails}: pos.\ \& inf.\ vol.\ superhyperbolic escape~\cite{OpenAI} \\
$N = 5$ & $d = 4$ & Holds~\cite{GrahamFive} & \textbf{Holds} (Theorems~\ref{thm:main}--\ref{thm:newton}, this paper) \\
$N = 5$ & $d = 5$ & Holds~\cite{GrahamFive} & Holds (companion paper~\cite{GrahamVel}) \\
$N = 5$ & $d \ge 6$ & Holds~\cite{GrahamFive,GrahamRank} & Holds ($d \ge 2N-4$, companion paper~\cite{GrahamVel}) \\
\midrule
$N \ge 6$ & $d = 2, 3$ & \textbf{Fails}: pos.\ \& inf.\ vol.\ blowup~\cite{OpenAI} & \textbf{Fails}: pos.\ \& inf.\ vol.\ blowup \& escape~\cite{OpenAI} \\
$N \ge 6$ & $d \ge 2N-4$ & Holds~\cite{GrahamRank} & Holds (companion paper~\cite{GrahamVel}) \\
\bottomrule
\end{tabular}
\caption{Phase-space Lebesgue-measure landscape for Newtonian $N$-body completeness and asymptotic velocities (fixed arbitrary positive masses).}
\label{tab:landscape}
\end{table}

\subsection{Why dimension four requires a separate method}

This work extends the companion five-dimensional study~\cite{GrahamVel} by a substantially different method, motivated by a scaling heuristic indicating why the quantitative five-dimensional volume estimates lose decay at $d = 4$.
Heuristically, in the five-dimensional scaling units (length $W^{-2}$, speed $W$, time $W^{-3}$, rescaled radius $Q = R W^2$), the final transverse phase-volume factor scales as $Q^{(5-d)/2}$: at $d = 5$ this equals $Q^0 = 1$, allowing the remaining inverse powers of $Q$ and $W$ to sum over dyadic scales, whereas at $d = 4$ the heuristic factor grows as $Q^{1/2}$ rather than decaying.
Likewise, the five-dimensional middle-flight estimate and certified passage-count bound are unavailable in $\R^4$.
Overcoming these dimension-four obstructions requires six linked ingredients, outlined in Section~\ref{sec:outline} and guided stage by stage in Appendix~\ref{app:proof}:
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
  \item a Pl\"ucker Pfaffian lower bound separating the generic angular-momentum bivector $L \in \bigwedge^2 \R^4$ from simple bivectors;
  \item a stripped retained-geometry representation, angular-momentum transport across successive encounters, and six-bin four-dimensional section volume counts eliminating listed encounter chains;
  \item a full-measure dichotomy separating trajectories confined within $O(|t|^{2/3})$ of a single fixed line from non-axial trajectories whose late switches attain super-polylogarithmic speed $(1 + \log R)^N \le w^6$ for every $N \in \N$, closing the off-axis regime unconditionally;
  \item fixed-line encounter and flux estimates eliminating shared same-ray departures, disjoint slow clusters, and finite-time pair-reordering encounters ($T < 1$), reducing counterexamples to infinite-duration fixed-line escapes ($T = 1$) with a fast escaping site;
  \item closure of separated fixed-line escapes via backward transport, launch-speed ceilings, outward-motion gap bounds, signed gravitational impulses, low-spin transverse volume exclusions, and continuation up to the next encounter, forcing every limiting fast launch to start with a coinciding third site ($X_0 = X_2$ or $X_0 = X_3$); and
  \item closure of clustered fixed-line escapes across all initial gap exponents $a_0$: 17-parameter phase-volume cells and boundary-corner elimination force $a_0 < 43/100$, simultaneous close-pair volume tests with strict saving $Q^{-67/100000}$ rule out $a_0 \le 0.158$, and straight-path-corrected velocity estimates with margin $-11/30000$ rule out the overlapping band $0.158 \le a_0 < 43/100$.
\end{enumerate}

\section{Related work}\label{sec:related}

We situate the four-dimensional five-body problem among classical results and recent 2026--2027 work on Newtonian singularities and superhyperbolic escape.

\paragraph{Classical foundations.}
Simon~\cite[Problem~1A]{Simon} asked for a proof that initial states without global Newtonian solutions in $\R^3$ have Lebesgue measure zero.
Saari~\cite{Saari73,Saari77} proved collision nullity for Newtonian systems and almost-everywhere global existence for four bodies in $d \in \{2, 3\}$.
Marchal and Saari~\cite{MS} classified final evolution and linked linear diameter growth $R(t) = O(t)$ to the existence of asymptotic velocities.
Fleischer and Knauf~\cite{FK} proved that initial data ending in finite-time collisions form a Lebesgue null set for all $N \ge 2$ and $d \ge 2$ under homogeneous potentials $1/r^\alpha$ ($0 < \alpha < 2$).
Knauf~\cite{Knauf} proved almost-everywhere existence of asymptotic velocities for $N \le 4$ bodies in $d \ge 3$ on every energy surface, together with general-$N$ reduction theorems used in~\cite{GrahamVel} and here.

\paragraph{Low-dimensional phase-volume thresholds (OpenAI, December 29, 2026).}
OpenAI~\cite{OpenAI} (preprint dated December 29, 2026; posted December 31, 2026 with a Lean formalization) treats arbitrary fixed positive masses in dimensions $d = 2$ and $d = 3$ only.
Its Theorem~1.1(i) gives almost-everywhere global completeness for $2 \le N \le 5$ and positive Liouville volume of finite-time noncollision blowup (with forward lifetime below any prescribed $\tau > 0$) for $N \ge 6$.
Its Theorem~1.1(ii) establishes almost-everywhere finite limiting mean velocities at both ends for $2 \le N \le 4$, and for $N \ge 5$ a positive-volume set of two-sided complete orbits satisfying $\diam(q(t))/t \to \infty$ as $t \to +\infty$.
Moreover, its Theorem~B directly proves infinite-volume realization of independently prescribed two-sided growth powers across laboratory, centered, energy, and regular joint volumes, yielding infinite phase volume of complete two-sided superhyperbolic orbits for $N \ge 5$ (for any interior algebraic growth power) and of finite-time explosions for $N \ge 6$.
In particular, \cite{OpenAI} is restricted to $d \in \{2, 3\}$ and does not treat $d \ge 4$.

\paragraph{Empty interior of escape sets (Chen, December 31, 2026 EST / January 1, 2027).}
Chen~\cite{Chen} (draft dated January 1, 2027; deposited on Zenodo December 31, 2026 EST) proves unconditionally in Theorem~1.1 that for every $N \ge 2$, every dimension $d \ge 2$, any fixed positive masses, and each sign of time $\sigma \in \{+, -\}$, the union $E_\sigma \cup H_\sigma$ of finite-time escape and complete superhyperbolic motion has empty interior in collision-free phase space, even when the escaping cluster partition and closest pair vary along the orbit.
In Proposition~4.1, explicitly taking OpenAI's Theorems~1.1, A, and B~\cite{OpenAI} as hypotheses in $d \in \{2, 3\}$, Chen instantiates OpenAI's Theorem~B directly (taking $\gamma = 11/10$ for complete two-sided superhyperbolic motion with $\diam(q(t)) \asymp |t|^{11/10}$ for $N \ge 5$, and $\gamma = 4$ with lifetime in $(0, \tau)$ for finite-time explosion for $N \ge 6$) to record the consequences for Simon's Problem~1A and Huang--Xue's Conjecture~3~\cite[Conjecture~3]{HX} and, combined with Theorem~1.1, exhibit infinite-volume escape sets with empty interior.
Chen's Theorem~1.1 does not yield measure-zero escape, and Proposition~4.1 applies only in $d \in \{2, 3\}$ conditionally on~\cite{OpenAI}.

\paragraph{High-dimensional angular-momentum completeness (Alagappan, December 26, 2026; Graham, January 1, 2027).}
Alagappan~\cite[item~13]{Alagappan} timestamped on December 26, 2026 an announcement (without proof text in the Zenodo record) stating that a finite-time Newtonian singularity in $\R^d$ forces angular momentum rank at most $2N - 4$, giving full-rank completeness and measure-zero singularities for $d \ge 2N - 2$.
In~\cite{GrahamRank}, the author proved and formalized in Lean that angular momentum rank greater than $2N - 6$ restricts any finite-time singularity to a single binary collision via a two-merger tidal estimate, lowering the sufficient dimension for almost-everywhere completeness by two to $d \ge 2N - 4$ (given Fleischer--Knauf collision nullity~\cite{FK}).

\paragraph{Power-law flux scaling and spatial four- and five-body results (Bora, January 1--2, 2027).}
In three preprints with Lean verification of their algebraic cores, Bora~\cite{BoraFlux,BoraFive,BoraFour} studied homogeneous potentials $r^{-\alpha}$:
\cite{BoraFlux} extends transfer-flux scaling laws and critical exponents for explosion and superhyperbolic escape to general $\alpha \in (0, 2)$ and $d \ge 2$;
\cite{BoraFive} establishes unconditional polynomial high-speed volume decay and almost-everywhere completeness for five bodies in $\R^3$ across $\alpha \in (0, \alpha_*)$ ($\alpha_* \approx 1.016928$); and
\cite{BoraFour} proves unconditional zero-volume superhyperbolic escape and almost-everywhere normal asymptotics for four bodies in $\R^3$ on every regular centered joint energy--angular-momentum level for $\alpha \in (3/4, 4/3)$ (with superhyperbolic exclusion on $(3/4, 2)$).
None of these preprints settles five-body asymptotic velocities in dimension four.

\paragraph{Five-body completeness and the companion $d = 5$ velocity paper (Tanaka, December 18, 2026; Graham, January 1--2, 2027).}
Tanaka~\cite{Tanaka} proved almost-everywhere global classical motion for five Newtonian bodies in $\R^3$ and provided the MIT-licensed Lean library \texttt{truth-mines} for stopping times, occupation estimates, and collision approaches.
Adapting that library, the author~\cite[Corollary~1]{GrahamFive} proved almost-everywhere global collision-free motion for five Newtonian bodies in every dimension $d \ge 4$, supplying the finite-time completeness input in $d = 4$.
Building on~\cite{GrahamFive,GrahamRank,Tanaka}, the companion paper~\cite{GrahamVel} proved almost-everywhere asymptotic velocities for $N \ge 3$ in $d \ge 2N - 4$ and for $N = 5$ in $d = 5$, while leaving $(N, d) = (5, 4)$ open.
The present paper closes this sole remaining dimension for five bodies via the four-dimensional angular-momentum, non-axial, encounter-counting, separated-flight, and clustered-flight arguments below.

\section{Main results}\label{sec:main}

Our main result is stated in both the explicit position--velocity formulation (\texttt{Five.Four.velocities}) and the equivalent position--momentum formulation (\texttt{Five.Four.newton} and \texttt{Five.Four.asymptotic\_velocities}), with no internal dynamical predicates in either explicit statement.

\begin{theorem}[Explicit position--velocity formulation]\label{thm:main}
Fix five positive masses $m_1,\dots,m_5 > 0$.
For Lebesgue-almost every initial state $(q_0, v_0)$ in $(\R^{4})^{10}$, there exists a unique global collision-free classical solution $(q, v)$ on $\R$ of Newton's velocity equations \eqref{eq:newton} with $q(0) = q_0$, $v(0) = v_0$, $q_i' = v_i$, and $q_i(t) \ne q_j(t)$ for all $t \in \R$ and $i \ne j$, together with finite vectors $v_i^+, v_i^- \in \R^4$ satisfying
\begin{equation}\label{eq:target-limit}
  \lim_{t \to +\infty} q_i(t)/t = v_i^+,
  \qquad
  \lim_{t \to -\infty} q_i(t)/t = v_i^-
  \qquad (1 \le i \le 5).
\end{equation}
\end{theorem}

\begin{theorem}[Position--momentum and Hamiltonian formulation]\label{thm:newton}
Fix five positive masses $m_1,\dots,m_5 > 0$.
For Lebesgue-almost every initial state $(q_0, p_0)$ in $(\R^{4})^{10}$, there exists a unique global collision-free classical solution $(q, p)$ on $\R$ of Hamilton's equations for \eqref{eq:hamiltonian} with $(q(0), p(0)) = (q_0, p_0)$, i.e., $q_i' = m_i^{-1} p_i$ and $p_i' = m_i q_i''$ as in \eqref{eq:newton}, such that both limits \eqref{eq:target-limit} exist as finite vectors in $\R^4$ for every $1 \le i \le 5$.
\end{theorem}

\subsection{Dynamical setup, rescaled diagrams, and residual events}\label{sec:setup-defs}

Before stating the four intermediate propositions, we define the centered coordinates, rescaled encounter diagrams, and full-measure dynamical events used in Propositions~\ref{prop:alternative}--\ref{prop:crowd-impossible}.
Fix positive masses $m_1,\dots,m_5 > 0$.
Given a global collision-free classical solution $(q,p)$ on $\R$ with $v_i = m_i^{-1} p_i$, pass to center-of-mass coordinates $x_i(t) = q_i(t) - q_{\mathrm{cm}}(t)$ and $u_i(t) = v_i(t) - v_{\mathrm{cm}}(t)$, where $q_{\mathrm{cm}} = (\sum_i m_i)^{-1}\sum_i m_i q_i$ and $v_{\mathrm{cm}} = \dot{q}_{\mathrm{cm}}$.
Define the mass-weighted radius and total centered angular-momentum bivector
\[
  R(t) = \|x(t)\|_m := \Bigl(\sum_{i=1}^5 m_i |x_i(t)|^2\Bigr)^{1/2},
  \qquad
  L := \sum_{i=1}^5 m_i\, x_i(t) \wedge u_i(t) \in \Lambda^2 \R^4.
\]
Conservation of $L$ means the simple-bivector distance margin $\inf_{a,b \in \R^4} \|L - a \wedge b\| \ge \delta > 0$ holds for all $t \in \R$ once it holds at $t = 0$; we call this conserved condition \emph{stable spin} with margin $\delta$ (\texttt{stableSpin}).

\paragraph{Four-site switches, scales, and limit diagrams.}
Whenever the orbit undergoes close approaches, replacing the closest binary pair at time $t$ by its center of mass reduces the five bodies to four effective sites labeled $A,B,C,D$ (indexed $0,1,2,3$), with pair $AB$ representing the initial close pair.
A \emph{switch} is a time interval $[t_n, r_n]$ between successive changes of closest pair or active cluster layout, and a \emph{gap} is the intervening open passage between switches during which the active separation exceeds the close-pair threshold; these are recorded along an increasing sequence of switch start times $t_n = l(n) \to +\infty$ with basic itinerary speed scale $w(n) \to +\infty$, four-site peak speed $W_n = w(n)^6$, and dimensionless rescaled radius $Q_n = R(t_n) W_n^2$ (when referencing Lean's clustered-launch module \texttt{Caravan.Rates}, we note that its notation $\Omega = \mathtt{Twins.size}$ and $\omega$ corresponds to $Q_n$ and $W_n$).
Rescaling space by $R(t_n)$ and time by $R(t_n)/W_n$ maps each switch $[t_n, r_n]$ to four rescaled site positions and velocities on $[0, T_n]$, where the \emph{compactified duration} $T_n = \min(1,\, W_n(r_n - t_n)/R(t_n)) \in (0,1]$ equals $1$ when the rescaled flight lasts at least unit rescaled time and satisfies $T_n < 1$ when the next encounter terminates the flight earlier.
Along a subsequence $\rho(n)$, convergence of the rescaled four-site data produces a \emph{limit diagram} $(X_0,X_1,X_2,X_3;\, V_0,V_1,V_2,V_3;\, T)$ with $X_0 = X_1$ (the initial close pair) and $T \in (0,1]$.
A limit diagram has a \emph{fast escaping site} (\texttt{Diagram.Fast}) if at least one site has nonzero limiting rescaled velocity $V_j \ne 0$ driving separation over the rescaled interval; it is \emph{listed} if it belongs to the finite catalogue of elementary leadership-transfer chains excluded by the four-dimensional \texttt{NoList} theorem (\texttt{Five.Four.Lead.no\_list}), and \emph{non-listed} otherwise.

\paragraph{Residual events and exponents.}
For a complete orbit $(q,p)$ with centered positions $x(t)$:
\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item \emph{Fixed-line confinement} (\texttt{Joint.Axis} / \texttt{EndAlternative}): there exist a unit vector $y \in S^3 \subset \R^4$, a start time $\alpha$, and a constant $K > 0$ such that for all $t \ge \alpha + 1$ the centered transverse radius $R_\perp(y; t) = (\sum_{i=1}^5 m_i |x_i(t) - \langle x_i(t), y \rangle y|^2)^{1/2}$ satisfies $R_\perp(y; t) \le R(\alpha+1) + K t^{2/3}$ (and analogously as $t \to -\infty$ for the backward end).
  \item \emph{Forward exclusion and axial failure}: \texttt{Five.Four.Exclusion} denotes the statement that for almost every initial state, every complete orbit has finite forward limiting mean velocity $v_i^+$ for all $1 \le i \le 5$. An orbit satisfies \emph{axial failure} (\texttt{AxialFailure}) if it fails forward convergence while belonging to the full-measure encounter-avoidance event (\texttt{Guarded} $\wedge$ \texttt{Secure}) and satisfying fixed-line confinement \texttt{Joint.Axis}.
  \item \emph{Full-measure encounter-avoidance conditions}:
  \texttt{OrderDomain} denotes the full-measure intersection of the non-axial dichotomy (\texttt{branches\_ae}), unobstructed-flight avoidance (\texttt{goodClean}), shared-switch axial avoidance (\texttt{Axial.safe}), and separated $B$-passes-$C$ intercept avoidance (\texttt{Intercept.safe}) together with exclusion of forward approaches and non-crowded $B$--$C$ crossings.
  \texttt{Axial.AD.Through.Sound} denotes the full-measure fixed-axis cruise encounter-avoidance event (holding a.e.\ for expanding complete orbits).
  \texttt{Neighbor.NoSame} asserts that no positive-duration limit diagram is a shared switch in which $B$ and $D$ depart along the same open ray from $A$ opposite $C$ (nor its time reversal when $T < 1$).
  \texttt{Diagram.Clustered} asserts that along every sufficiently long late switch with $W_n(r_n - t_n) \ge \varepsilon R(t_n)$, the retained endpoints remain clustered near the active layout.
  \item \emph{Fixed-axis long fast flights} (\texttt{Five.Four.Slug.FastOnly}): a complete orbit satisfying \texttt{AxialFailure}, \texttt{Axial.AD.Through.Sound}, \texttt{stableSpin} for some $\delta > 0$, and (for every closest-pair edge selection) \texttt{OrderDomain}, \texttt{Joint.Axis}, and \texttt{Neighbor.NoSame}, such that beyond any start time $B$ there is a switch chain obeying \texttt{Diagram.Clustered} with $w(n) \to \infty$ that admits a geometrically accelerating non-listed subsequence $\rho(n)$ ($q^k w(\rho_i)^6 \le L_0 w(\rho_{i+k})^6$ and $q^k R(t_{\rho_i}) \le 2 R(t_{\rho_{i+k}})$ for some $q > 1, L_0 > 0$) converging to an infinite-duration limit diagram ($T = 1$) with a fast escaping site and either a \emph{clustered start} ($X_0 = X_2$ or $X_0 = X_3$) or a \emph{separated start} ($X_0 \ne X_2, X_3$) satisfying $w(\rho_n)^6 \le 2 R(t_{\rho_n})^{0.092}$ eventually.
  \item \emph{Initial gap exponent $a_0$ and clustered residual launches} (\texttt{LastCrowd}): in the clustered start branch ($T = 1$, $X_0 = X_2 \lor X_0 = X_3$), along an ultrafilter $\mathcal{U} \le \mathrm{atTop}$ on switch indices, let $\Lambda_n = \mathtt{Twins.gap}$ be the rescaled initial separation between the close pair and the third coinciding site and $\kappa_{0,n} = \mathtt{Twins.burden}$ be the angular-momentum burden. The exact power-law exponents $(p_0, a_0, i_0)$ relative to $Q_n$ are defined by $W_n \sim Q_n^{p_0}$, $\Lambda_n \sim Q_n^{a_0}$, and $\kappa_{0,n} \sim Q_n^{i_0}$ along $\mathcal{U}$ (i.e.\ upper and lower power exponents agree along $\mathcal{U}$). An orbit satisfies \texttt{LastCrowd} if it satisfies the bundled full-measure clustered volume tests (\texttt{Caravan.Tests}) and admits a clustered long-flight ultrafilter structure (\texttt{Caravan.Crowd}) carrying fixed-line confinement, the outward-motion patrol bound, the rate inequalities \eqref{eq:caravan-rates}--\eqref{eq:upper-half}, and the strict gap ceiling $a_0 < 43/100$.
\end{itemize}

\subsection{Intermediate propositions}\label{sec:propositions}

The proof proceeds through four intermediate propositions, each formalized directly in Lean (Table~\ref{tab:lean-coverage}):

\begin{proposition}[Two-sided fixed-line alternative]\label{prop:alternative}
Fix five positive masses $m_1,\dots,m_5 > 0$ in $\R^4$.
For Lebesgue-almost every initial state $(q_0, p_0)$ in $(\R^{4})^{10}$, the unique global collision-free classical solution satisfies, in each time direction $t \to +\infty$ and $t \to -\infty$ separately, either finite convergence \eqref{eq:target-limit} for all five bodies or fixed-line confinement within $O(|t|^{2/3})$ of a single line through the origin (\texttt{EndAlternative}; \texttt{Five.Four.five\_body\_alternative}).
\end{proposition}

\begin{proposition}[Reduction to fixed-axis long fast flights]\label{prop:fastonly}
Fix five positive masses $m_1,\dots,m_5 > 0$ in $\R^4$.
Forward asymptotic velocity exclusion (\texttt{Five.Four.Exclusion}) holds if and only if, for Lebesgue-almost every initial state, no complete orbit satisfies the fixed-axis long fast-flight condition \texttt{Five.Four.Slug.FastOnly} defined in Subsection~\ref{sec:setup-defs} (\texttt{Five.Four.Slug.fast\_only\_iff}).
\end{proposition}

\begin{proposition}[Elimination of separated long flights]\label{prop:crowded}
Fix five positive masses $m_1,\dots,m_5 > 0$ in $\R^4$.
For Lebesgue-almost every initial state, every complete orbit failing forward asymptotic velocity that satisfies fixed-line confinement (\texttt{Joint.Axis}) and the encounter domain (\texttt{OrderDomain}), and whose switch sequence (\texttt{Diagram.Series}) converges to an infinite-duration limit diagram ($T = 1$) with a fast escaping site (\texttt{Fast}), has a clustered limit start ($X_0 = X_2$ or $X_0 = X_3$; \texttt{Five.Four.Harbor.Sail.crowded\_ae}).
\end{proposition}

\begin{proposition}[Elimination of clustered residual launches and forward exclusion]\label{prop:crowd-impossible}
Fix five positive masses $m_1,\dots,m_5 > 0$ in $\R^4$.
On a full-measure set in phase space, initial gap exponents $a_0 \ge 43/100$ are eliminated (\texttt{Caravan.record\_ae}), packaging every complete orbit failing forward convergence into the clustered residual structure \texttt{LastCrowd} with strict bound $a_0 < 43/100$ (\texttt{Five.Four.residual\_ae}).
Every complete orbit satisfying \texttt{LastCrowd} then leads to a contradiction across $a_0 < 43/100$ (splitting at $a_0 = 0.158$ in \texttt{Caravan.Crowd.impossible}), proving \texttt{Five.Four.Exclusion} (\texttt{Five.Four.exclusion}).
\end{proposition}

\section{Structure of the proof}\label{sec:outline}

The complete, machine-checked proof resides in the Lean~4 development (Section~\ref{sec:verification}); the proof proceeds in six stages using the centered four-site coordinates $(X_0,\dots,X_3; V_0,\dots,V_3; T)$ and scales $W_n = w(n)^6$, $Q_n = R(t_n) W_n^2$ of Subsection~\ref{sec:setup-defs}, with a mathematical proof outline and guide in~Appendix~\ref{app:proof} and the Lean coverage map in~Appendix~\ref{app:coverage} (Table~\ref{tab:lean-coverage}):
\begin{enumerate}[label=(\arabic*),leftmargin=*,itemsep=2pt]
  \item \textbf{Pl\"ucker spin margin and itineraries (Appendix~\ref{sec:setup}).}
  Because the Pfaffian $\pf(L) = L_{01}L_{23} - L_{02}L_{13} + L_{03}L_{12}$ vanishes on simple bivectors and is nonzero on an explicit five-body state, generic four-dimensional orbits maintain a positive distance from simple bivectors. Paired with four-dimensional five-body completeness~\cite[Corollary~1]{GrahamFive}, failure of forward convergence forces arbitrarily late infinite chains of switches and gaps, reducing Theorems~\ref{thm:main} and~\ref{thm:newton} by time reversal to forward exclusion.
  \item \textbf{Elimination of listed chains and encounter counts (Appendix~\ref{sec:encounters}).}
  Stripping the five-dimensional certified count to retained geometry, transporting angular momentum across successive leadership transfers, and summing six-bin four-dimensional section hitting volumes eliminate all eventually listed chains; unobstructed-flight, axial, and intercept volume counts then restrict surviving limit diagrams.
  \item \textbf{Non-axial dichotomy and off-axis closure (Appendix~\ref{sec:non-axial}).}
  Tube occupation bounds and second-moment determinant growth force either confinement within $O(|t|^{2/3})$ of a fixed line or super-polylogarithmic speed $(1 + \log R)^N \le w^6$ for every $N \in \N$ along late switches. That logarithmic speed room closes the entire off-axis regime unconditionally, proving Proposition~\ref{prop:alternative}.
  \item \textbf{Fixed-line elimination of three families (Appendix~\ref{sec:three-families}).}
  Along a fixed line, sideways displacement is bounded by $O(|b-a|^{2/3})$, which rules out shared same-ray departures, disjoint aligned slow clusters, and all finite-duration pair-reordering encounters ($T < 1$, across all three fold labels $k \in \{0, 1, 2\}$), proving Proposition~\ref{prop:fastonly}.
  \item \textbf{Closure of separated fixed-line escapes (Appendix~\ref{sec:separated}).}
  For separated starts ($X_0 \ne X_2, X_3$), launch-speed ceilings ($w(n)^6 \le 2R(t_n)^{0.092}$), outward-motion gap bounds, signed gravitational impulses across projected crossings, low-spin transverse volume exclusions, and continuation up to the next close encounter rule out every separated parameter range and establish Proposition~\ref{prop:crowded}.
  \item \textbf{Closure of clustered fixed-line escapes and final assembly (Appendices~\ref{sec:crowded}--\ref{sec:final-step}).}
  For clustered starts ($X_0 = X_2 \lor X_0 = X_3$), 17-parameter phase-volume cells and boundary-corner elimination force initial gap exponent $a_0 < 43/100$; simultaneous close-pair volume tests with strict saving $Q^{-67/100000}$ eliminate $a_0 \le 0.158$; and straight-path-corrected velocity estimates with margin $-11/30000$ eliminate $0.158 \le a_0 < 43/100$, proving Proposition~\ref{prop:crowd-impossible} and hence Theorems~\ref{thm:main} and~\ref{thm:newton}.
\end{enumerate}

\section{Formal verification}\label{sec:verification}

The complete proof is formalized and checked in Lean~4 (Lean~4.35.0 with pinned Mathlib), containing the exact transitive import closure of the six bound declarations: 3,288 four-dimensional modules (\texttt{Five/DimFour*.lean}) alongside 1,622 shared companion five-body modules (\texttt{Five/*.lean}, reused from the companion library~\cite{GrahamVel}; compared with published v1, 147 shared files differ in comments and five in numeric digit separators) and 51 shared \texttt{NBody/*.lean} modules from~\cite{GrahamFive,Tanaka} (4,961 upstream modules plus \texttt{Challenge.lean}).
The standalone entry module \texttt{Challenge.lean} restates both main theorems in pure Mathlib notation (\texttt{EuclideanSpace $\R$ (Fin 4)}, \texttt{HasDerivAt}, \texttt{Tendsto}, and Lebesgue measure \texttt{MeasureTheory.volume}) with no custom dynamical predicates, matching Theorems~\ref{thm:main} and~\ref{thm:newton} quantifier by quantifier:
\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item \texttt{Challenge.velocities} (directly applying \texttt{Five.Four.velocities} in \texttt{Five/DimFourVelocities.lean}) matches Theorem~\ref{thm:main}: universally quantified over \texttt{m : Fin 5 $\to \R$} with \texttt{hm : $\forall$ i, 0 < m i}, for almost every \texttt{z : Q $\times$ Q} under \texttt{volume} (with \texttt{Q := Fin 5 $\to$ EuclideanSpace $\R$ (Fin 4)}), there exists a global collision-free classical solution \texttt{(q, v)} on $\R$ with \texttt{q 0 = z.1}, \texttt{v 0 = z.2}, \texttt{HasDerivAt} velocity equations \eqref{eq:newton}, \emph{uniqueness} among all collision-free solutions sharing \texttt{(z.1, z.2)}, and finite limits \texttt{a, b} of \texttt{(1/t) $\cdot$ q t i} at \texttt{atTop} and \texttt{atBot} for every \texttt{i : Fin 5}.
  \item \texttt{Challenge.newton} (directly applying \texttt{Five.Four.newton} in \texttt{Five/DimFourNewton.lean}, equivalent to \texttt{Five.Four.asymptotic\_velocities} in \texttt{Five/DimFourMain.lean}) matches Theorem~\ref{thm:newton} with the identical universal mass quantifiers, full-volume \texttt{$\forall^m$ z}, canonical Hamiltonian \texttt{HasDerivAt} equations for \texttt{(q, p)}, \emph{uniqueness} of \texttt{(q, p)}, and both two-sided \texttt{Tendsto} limits \eqref{eq:target-limit}.
  \item Propositions~\ref{prop:alternative}--\ref{prop:crowd-impossible} correspond to \texttt{Five.Four.five\_body\_alternative}, \texttt{Five.Four.Slug.fast\_only\_iff}, \texttt{Five.Four.Harbor.Sail.crowded\_ae}, and \texttt{Five.Four.exclusion} (via \texttt{Five.Four.residual\_ae} and \texttt{Five.Four.SphereException.Caravan.Crowd.impossible}), as mapped stage by stage in Table~\ref{tab:lean-coverage}.
\end{itemize}
All formalized declarations contain no \texttt{sorry} and depend only on Lean's three standard axioms (\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
Compile-time \texttt{\#guard\_msgs} axiom guards appear exclusively in \texttt{Challenge.lean} (for \texttt{Challenge.velocities} and \texttt{Challenge.newton}), while \texttt{Five/DimFourVelocities.lean}, \texttt{Five/DimFourNewton.lean}, \texttt{Five/DimFourMain.lean}, and \texttt{Five/DimFourBothEnds.lean} emit \texttt{\#print axioms} diagnostic reports.
The Lean formalization verifies only the four-dimensional result (Theorems~\ref{thm:main} and~\ref{thm:newton} and Propositions~\ref{prop:alternative}--\ref{prop:crowd-impossible}); identifying dimension four as the sharp dimensional threshold additionally relies on the cited lower-dimensional superhyperbolic escape theorem~\cite[Theorem~1.1(ii)]{OpenAI} ($d \in \{2, 3\}$, not replayed in Lean here) and the companion higher-dimensional theorems~\cite{GrahamVel} ($d \ge 5$), which lie outside this package's formal check.
Build instructions, dependency pins, and further verification notes accompany the code package.

The four-dimensional Lean modules were developed by the author's AI system working under the author's direction, reusing shared modules from~\cite{GrahamFive,GrahamVel} and Tanaka's MIT-licensed \texttt{truth-mines} library~\cite{Tanaka}.

\begin{appendices}

\section{Proof outline and guide to the Lean development}\label{app:proof}

The complete, machine-checked proof of Theorems~\ref{thm:main} and~\ref{thm:newton} and Propositions~\ref{prop:alternative}--\ref{prop:crowd-impossible} is the Lean~4 development described in Section~\ref{sec:verification}.
This appendix provides a mathematical proof outline and guide to the six stages, stating the key non-routine arguments alongside their exact Lean declarations in the four-dimensional module hierarchy (\texttt{Five/DimFour*.lean}, 3,288 modules in the exact transitive closure of the six bound declarations).

\subsection{Pl\"ucker spin margin, completeness, and exceptional itineraries}\label{sec:setup}

\leanmods{\texttt{DimFourSpin}, \texttt{DimFourMotion}, \texttt{DimFourItinerary}.}

In $\R^4$, the total centered angular momentum is a bivector $L = \sum_{i=1}^5 m_i\, x_i \wedge u_i \in \bigwedge^2 \R^4$.
Its Pfaffian polynomial
\[
  \pf(L) = L_{01} L_{23} - L_{02} L_{13} + L_{03} L_{12}
\]
satisfies $\pf(a \wedge b) = (a_0 b_1 - a_1 b_0)(a_2 b_3 - a_3 b_2) - (a_0 b_2 - a_2 b_0)(a_1 b_3 - a_3 b_1) + (a_0 b_3 - a_3 b_0)(a_1 b_2 - a_2 b_1) = 0$ identically on all simple bivectors $a \wedge b$ (\texttt{Generic.simple}).
Conversely, placing bodies $0,1$ with opposite momenta in the $(e_0, e_1)$ plane, bodies $2,3$ with opposite momenta in the $(e_2, e_3)$ plane, and body $4$ at rest at the origin yields $L_{01} = m_0 m_1^2 + m_1 m_0^2$, $L_{23} = m_2 m_3^2 + m_3 m_2^2$, and all other components zero, so $\pf(L) = (m_0 m_1^2 + m_1 m_0^2)(m_2 m_3^2 + m_3 m_2^2) > 0$ (\texttt{Generic.exampleValue}).
Because $\pf(L)$ is a non-identically-zero real polynomial on $(\R^4)^5 \times (\R^4)^5$, its zero set has Lebesgue measure zero.
Since $\pf$ is continuous and vanishes on the closed cone $\mathcal{S} = \{a \wedge b : a,b \in \R^4\}$ of simple bivectors, every state with $\pf(L) \ne 0$ satisfies $\inf_{S \in \mathcal{S}} \|L - S\| \ge \delta$ for some $\delta > 0$, establishing almost-everywhere \texttt{stableSpin} (\texttt{Generic.ae\_away}).

Intersecting this spin margin with four-dimensional five-body completeness~\cite[Corollary~1]{GrahamFive} yields unique global collision-free classical motion for almost every initial state in both velocity and canonical momentum coordinates (\texttt{Ordinary.global}, \texttt{Ordinary.assemble}).
Along a complete orbit with conserved spin margin $\delta > 0$ whose forward mean velocity $q_i(t)/t$ fails to converge, the Marchal--Saari classification~\cite{MS} forces superlinear diameter growth $\limsup_{t \to +\infty} R(t)/t = \infty$, which in turn produces arbitrarily late infinite chains of switches and gaps (\texttt{itinerary\_ae}).
Because time reversal $(q(t), p(t)) \mapsto (q(-t), -p(-t))$ preserves Lebesgue measure and Hamilton's equations while interchanging $t \to +\infty$ and $t \to -\infty$, the two-sided theorems reduce to the forward exclusion statement \texttt{Five.Four.Exclusion} (\texttt{forward\_iff}, \texttt{main\_of\_exclusion}).

\subsection{Four-dimensional \texttt{NoList} and encounter counts}\label{sec:encounters}

\leanmods{\texttt{DimFourBare*} (8), \texttt{DimFourLead}--\texttt{DimFourUnpaid} (30), \texttt{DimFourApply*} (35), \texttt{DimFourCap*} (93), \texttt{DimFourBin*} (16), \texttt{DimFourArms*} (22), \texttt{DimFourDesign*} (9), \texttt{DimFourSetting*} (7), \texttt{DimFourNoList}; encounter counts \texttt{DimFourClear*} (22), \texttt{DimFourCleanAll}, \texttt{DimFourGoodClean}, \texttt{DimFourAxial*} (51), \texttt{DimFourOrderBC} and \texttt{DimFourOrder*} (43).}

\paragraph{Part A: Elimination of listed itineraries (\texttt{Lead.no\_list}).}
Because the five-dimensional \texttt{Certified} count bound fails in $\R^4$, the four-dimensional layer strips \texttt{Certified} via \texttt{BareItem} (\texttt{DimFourBarePieces}--\texttt{DimFourBareLinks}), keeping only the shared-pair condition and retained geometry, and proves the four-dimensional \texttt{Five.Tail.NoList} in four steps.

First, along a fixed projection axis, a close encounter transfers leadership while preserving a lower bound on projected speed (\texttt{Lead.Bound.stretch}).
Choosing constants uniformly over the finitely many five-mass partitions (\texttt{Lead.settings}), \texttt{Lead.Setting.consecutive} excludes inward direction cosine below $-1/2$ for the second of two consecutive ordinary transfers: applying the later projection axis to both transfers, the momentum balance between the departing cluster (reciprocal mass fraction $A > 1$) and its diameter displacement $d$ forces $4Ad < (A-1)v_{\mathrm{proj}}$, where $v_{\mathrm{proj}}$ is the later leader's projected speed, preventing reversal below cosine $-1/2$.
For each retained piece $b$ with active subsystem $A_b$, departure time $d_b$, radius scale $D_b$, speed scale $M_b$, and active angular momentum $J(A_b, x(t), v(t))$, set $\mathrm{spinAt}_b(t) := 1 + \|J(A_b, x(t), v(t))\|$, define the departure spin budget $\mathrm{payment}_b := \mathrm{spinAt}_b(d_b)$, and define the early-sample spin budget $\mathrm{atCut}_{b,b+1} := \mathrm{spinAt}_{b+1}(d_b + a_* D_b / M_b)$ at the fixed cut fraction $a_* > 0$ (\texttt{DimFourBareArms}, \texttt{DimFourSample}).
On an eventually listed chain, \texttt{Lead.ordinary\_tail} extracts a late sequence of ordinary transfers with infinitely many leadership changes (\texttt{OrdinaryTail.order}).
Because conserved total angular momentum $L$ stays at distance $\ge \delta > 0$ from simple bivectors, the active bivectors at $d_b$ and $d_b + a_* D_b/M_b$ cannot cancel the orbital contribution $D_b M_b$, forcing the open-step spin-radius bound
\begin{equation}\label{eq:open-step}
  D_b M_b \le 2 H_0^2 U_b V_b
\end{equation}
at each change after the first (\texttt{OrdinaryTail.open\_step}), where $H_0 > 0$ is the uniform passage-cost constant determined by the masses, $\delta$, $\|L\|$, and geometric cut parameters (\texttt{DimFourRegular}), $U_b = \mathrm{payment}_b$, and $V_b = \mathrm{atCut}_{b,b+1}$.

Second, on a Newtonian block of physical duration $\Delta t > 0$ whose active cluster has diameter $O(\ell)$ at time $h \in (0,\Delta t]$, estimating the internal velocity by $O(D^{-1/2} + \ell/h)$ gives the initial spin cap $1 + \|J(0)\| \lesssim \sqrt{D} + D\ell/h$ (\texttt{Flight.ArcData.cap}), while integrating the $O(r^{-2})$ tidal torque of the receding remote bodies along an arc of speed $M$ from radius $\gtrsim D$ yields total spin drift $\int_0^{\Delta t} \|\dot{J}\|\,dt \lesssim M^{-1}\log(1 + M\Delta t/D)$ (\texttt{Flight.ArcData.transport}).
Propagating these two bounds across consecutive leadership changes $n \to b$ yields $V_n \le C(\sqrt{D_n} + D_n M_n \ell / D_b)$, $V_n \le C D_n M_n$, and $U_b \le C(1 + \log D_b) V_n$.
Now suppose for contradiction that for some fixed $B > 0$ and $s \in \N$, every sufficiently late change $b$ admitted a narrow instant with active diameter $\ell > 0$ satisfying $\ell^2 M_b^3 \le B(1+\log D_b)^s U_b V_b$.
Substituting that upper bound on $\ell$ into $V_n \le C(\sqrt{D_n} + D_n M_n \ell / D_b)$ and propagating through $U_b \le C(1+\log D_b) V_n$ forces the dimensionless ratio $U_b V_b / (D_b M_b)$ to contract below $(2H_0^2)^{-1}$ along the growing radius sequence, contradicting \eqref{eq:open-step} (\texttt{Price.impossible} in \texttt{DimFourPrice}, \texttt{DimFourPaid}, \texttt{DimFourUnpaid}).
Therefore, for any fixed $B > 0$ and $s \in \N$, arbitrarily late changes $b$ satisfy
\begin{equation}\label{eq:wide-interval}
  \ell^2 M_b^3 > B (1 + \log D_b)^s \cdot \mathrm{payment}_b \cdot \mathrm{atCut}_{b,b+1}
\end{equation}
for every positive active diameter bound $\ell$ at every time of interval $b$ (\texttt{Lead.OrdinaryTail.large\_diameter} in \texttt{DimFourUnpaid}).
Selecting a fast true endpoint of the retained interval with diameter scale $d$ and right-endpoint angular budget $S \le 2 H_0 V_b$ yields $d^2 M^3 > K (1 + \log D)^{12} H S$ arbitrarily late (\texttt{DimFourBinLog}, used in \texttt{DimFourBinLoud} and \texttt{DimFourBinRate}, building on \texttt{DimFourApplyData}--\texttt{DimFourApplyPhysical}).

Third, for two measurable four-dimensional sections --- hitting a sphere away from a close approach (\texttt{Cap.Ordinary.claim}) and a frozen-predictor closest-approach section (\texttt{Cap.BC.claim}) --- integrating the transverse position-velocity cross-section in $(\R^4)^5 \times (\R^4)^5$ yields a geometric factor $D/(d\, W^{7/2})$ (the $d^{-1} W^{-7/2}$ scaling reflects three transverse spatial directions and four velocity coordinates in $\R^4$ constrained by energy and closest-approach time), further multiplied by the two angular-momentum slice cutoffs $\min(1, U/(dW))$ and $\min(1, S/(DM))$, giving the physical hitting-volume rate
\begin{equation}\label{eq:cap-rate}
  \frac{D}{d\, W^{7/2}}
  \min\!\left(1, \frac{U}{d W}\right)
  \min\!\left(1, \frac{S}{D M}\right)
\end{equation}
up to bin and calibration factors (\texttt{Cap.Physical.rate}).
Because the exponent-$12$ logarithmic gap $d^2 M^3 > K (1 + \log D)^{12} H S$ forces the product of the two angular cutoffs and $D/(d W^{7/2})$ to decay faster than $(1 + \log D)^{-2}$ across six simultaneous dyadic bins, summing \eqref{eq:cap-rate} over all six dyadic indices converges and yields almost-sure avoidance of any countable pre-chosen detector menu by Borel--Cantelli (\texttt{DimFourBinSum}--\texttt{DimFourBinGeneric}, \texttt{Bin.generic}).
Constructing a countable menu of scaled endpoint tests and comparison schedules prior to observing the orbit (\texttt{DimFourArmsPolicy}--\texttt{DimFourSettingUniform}) ensures that every sufficiently high launch on a listed tail is detected (\texttt{Lead.Design.Album.hit}), so \texttt{Lead.Design.Album.excluded} contradicts \texttt{Bin.generic} and proves \texttt{Five.Four.Lead.no\_list}.

\paragraph{Part B: Unobstructed-flight, axial, and intercept encounter counts.}
After \texttt{NoList}, three full-measure encounter-avoidance events govern the subsequent reductions, each proved by Borel--Cantelli over countable dyadic schedules in $\R^4$:
\begin{itemize}[leftmargin=*,itemsep=2pt]
  \item \emph{Unobstructed flights (\texttt{Five.Four.goodClean}).}
  Summing the 4D unobstructed-flight crossing measure over dyadic scales $(R, W)$ gives volume $O(1/(W(1 + \log R)^2))$, which is summable once a logarithmic factor is supplied either by fixed-line transverse confinement at low speeds or directly by super-polylogarithmic speed \eqref{eq:non-axial} off-axis (\texttt{DimFourClear*}, \texttt{DimFourCleanAll}, \texttt{DimFourGoodClean}).
  \item \emph{Axial shared-switch encounters (\texttt{Axial.safe\_expanding}, \texttt{Axial.safe}, \texttt{Axial.noShared}).}
  In a shared switch $AB \to AC$ where $A$ passes $D$, recentering the Newtonian predictor at the $A,C$ center of mass removes the dominant $A$--$C$ pull so the residual $A$--$D$ trajectory is linear to within the close-pass radius; the resulting 4D close-pass phase volume sums to zero measure (\texttt{DimFourAxial*}).
  \item \emph{Separated $B$-passes-$C$ intercepts (\texttt{Intercept.safe}, \texttt{Intercept.domain}).}
  In separated configurations where $B$ passes $C$, ordering bounds separate the remote pair cleanly enough that the 4D close-pass cross-section volume is summable over dyadic encounter scales, ruling out the corresponding intercept regime (\texttt{DimFourOrderBC}, \texttt{DimFourOrder*}).
\end{itemize}

\subsection{Non-axial estimate and proof of Proposition~\ref{prop:alternative}}\label{sec:non-axial}

\leanmods{\texttt{DimFourSelection}, \texttt{DimFourStrongPick}, \texttt{DimFourAccelerating}, \texttt{DimFourJoint*} (36), \texttt{DimFourSlab*} (3), \texttt{DimFourTube*} (27), \texttt{DimFourExpanded*} (20), \texttt{DimFourJet*} (5), \texttt{DimFourSlope*} (5), \texttt{DimFourAffine}, \texttt{DimFourOriented*} (10), \texttt{DimFourStem*} (20), \texttt{DimFourBranches}, \texttt{DimFourLongNoSame}, \texttt{DimFourOrderTerminate}, \texttt{DimFourFixedAxis}, \texttt{DimFourEndAlternative}, \texttt{DimFourBothEnds}.}

Combining \texttt{itinerary\_ae} and \texttt{Lead.no\_list} with compactness of rescaled four-site diagrams extracts a subsequence with common layout, positive limit duration $T > 0$, and non-listed limit diagram (\texttt{exceptional\_ae}, \texttt{exclusion\_iff}).
Because $R(t)/t \to \infty$, taking a convex lower envelope of $R(t)$ along switch times upgrades this subsequence to simultaneous geometric growth of speed and radius, $q^k w(\rho_i)^6 \le L_0 w(\rho_{i+k})^6$ and $q^k R(t_{\rho_i}) \le 2 R(t_{\rho_{i+k}})$ for constants $q > 1, L_0 > 0$ (\texttt{accelerating\_ae}, \texttt{accelerating\_iff}).

By compactness of the unit sphere $S^3 \subset \R^4$, the transverse radius $R_\perp(y; t) = (\sum_i m_i |x_i(t) - \langle x_i(t), y\rangle y|^2)^{1/2}$ obeys a sharp dichotomy (\texttt{DimFourJointAxis.axis}): either there exists $y \in S^3$ with $R_\perp(y; t) \le R(\alpha+1) + K t^{2/3}$ for all $t \ge \alpha + 1$ (\texttt{Joint.Axis}), or there exists $c > 0$ such that $\inf_{y \in S^3} R_\perp(y; t) \ge c t$ eventually (\texttt{Joint.true\_separation}), with past sustained high-speed intervals controlled by \texttt{Joint.past\_kinetic}.
In the off-axis case ($\neg \mathtt{Joint.Axis}$), true separation forces distinct clusters at late times to span at least a two-dimensional cone of opening $\gtrsim c$, so the projected second-moment determinant of $q(t)/t$ grows by a uniform factor across grouping changes (\texttt{Joint.determinant}, \texttt{Joint.long\_gap}).

We claim that off-axis, for every $N \in \N$, every sufficiently late active switch starting at radius $R$ satisfies
\begin{equation}\label{eq:non-axial}
  (1 + \log R)^N \le w^6.
\end{equation}
Suppose instead that $w^6 < (1 + \log t_*)^N$ along arbitrarily late switches.
Slow speed relative to $\log t_*$ forces an enlarged transition at a larger distance threshold $H$ where three initial centers extrapolate linearly back toward the origin with controlled velocity drift (\texttt{Expanded.launches}), while slope separation bounds the Newtonian torque across the entire reading interval (\texttt{Expanded.torque}).
This traps the trajectory inside a four-dimensional \emph{stem capture tube} of spatial scale $H^{13}$, angular aperture $12 H^2 \varepsilon r$, and duration at least $r/H^{13}$ (\texttt{Stem.block}, \texttt{Stem.escape\_log}).
On Cartesian phase sets, integrating the tube cross-section and angular aperture gives an occupation phase-volume factor $D^6 W^{-8} J / Q$ (\texttt{Tube.double}, \texttt{Tube.sight\_volume}, \texttt{Tube.occupation}), which is summable over dyadic scales; by Borel--Cantelli, almost every orbit avoids all such late stem capture arcs (\texttt{Tube.free\_ae}, \texttt{Tube.Free.arcs}), contradicting the assumption $w^6 < (1 + \log t_*)^N$.
Hence almost every counterexample satisfies \texttt{Five.Four.Branches} (\texttt{Stem.fast}, \texttt{branches\_ae}): either \texttt{Joint.Axis} holds, or \eqref{eq:non-axial} holds for every $N \in \N$.

Pointwise assembly of \texttt{Late}, \texttt{Tube.Free}, \texttt{GoodClean}, \texttt{Axial.Safe}, and \texttt{Intercept.Safe} yields \texttt{OrderDomain} (\texttt{Five.Four.ordered} in \texttt{DimFourOrderSelect}).
Intersecting the corresponding full-measure events gives \texttt{Five.Four.crowded\_ae} (\texttt{DimFourObstructionsAE}): for almost every initial state, every complete trajectory failing forward convergence satisfies \texttt{Five.Four.Crowded} (\texttt{DimFourCrowded}), meaning it obeys \texttt{Branches}, \texttt{GoodClean}, \texttt{Axial.Safe}, and \texttt{Intercept.Safe} and, for every \texttt{Late} configuration, satisfies \texttt{OrderDomain}, excludes unobstructed forward and backward approaches (\texttt{NoApproach}), and obeys \texttt{Diagram.Clustered} on every switch chain.
(Note that \texttt{Five.Four.crowded\_ae} is distinct from the later Stage~5 theorem \texttt{Five.Four.Harbor.Sail.crowded\_ae} of Proposition~\ref{prop:crowded}, which assumes \texttt{Joint.Axis}, \texttt{OrderDomain}, \texttt{Diagram.Series} at $T = 1$, and \texttt{Fast} to deduce a clustered limit start $X_0 = X_2 \lor X_0 = X_3$.)
From \texttt{Five.Four.Crowded}, \texttt{Crowded.obstructions} (\texttt{DimFourObstructions}) and \texttt{obstructions\_iff} reduce surviving counterexamples to four residual limit families in \texttt{Five.Four.Residual}: (I) infinite-duration fast site ($T = 1$, $\mathtt{Fast}$), (II) finite-time twin fold ($T < 1$, $\mathtt{Fold.twin}$), (III) shared same-ray departure ($\mathtt{SameShape}$), and (IV) disjoint aligned slow cluster.
Off-axis ($\neg \mathtt{Joint.Axis}$), the super-polylogarithmic speed \eqref{eq:non-axial} overwhelms every fixed power of $\log R$ in the transverse and angular error bounds, directly feeding into \texttt{Axial.AD.Long.no\_same} (\texttt{DimFourLongNoSame}) to rule out same-ray departures and into \texttt{OrderDomain.no\_pick} (\texttt{DimFourOrderTerminate}) to eliminate every non-listed limit diagram altogether.
Hence \texttt{Five.Four.only\_axis\_ae} (\texttt{DimFourFixedAxis}) forces \texttt{Joint.Axis} whenever forward asymptotic velocity fails; pairing with completeness and time reversal proves \texttt{Five.Four.end\_alternative} and \texttt{Five.Four.five\_body\_alternative}, establishing Proposition~\ref{prop:alternative}.

\subsection{Fixed-axis elimination of three families and proof of Proposition~\ref{prop:fastonly}}\label{sec:three-families}

\leanmods{\texttt{DimFourFixedAxis}, \texttt{DimFourCruise*} (including \texttt{DimFourCruiseNoSame}, \texttt{DimFourCruiseThree}, \texttt{DimFourCruiseAE}), \texttt{DimFourOrderSlugCD*} (including \texttt{DimFourOrderSlugCDRejectSlow}, \texttt{DimFourOrderSlugCDTwo}), \texttt{DimFourSphereException*} (including \texttt{DimFourSphereExceptionLateAE}, \texttt{DimFourSphereExceptionLateClosed}), \texttt{DimFourAxialTwinPlume*} (including \texttt{DimFourAxialTwinPlumeAE}), \texttt{DimFourHarborRoutes}, \texttt{DimFourHarborFastOnly}.}

With the non-axial branch closed, every remaining counterexample satisfies the fixed-line bound \texttt{Joint.Axis}: $R_\perp(y; t) \le R(\alpha+1) + K_0 t^{2/3}$ for $t \ge \alpha + 1$.
For any late subinterval $[a,b]$ with $a \ge \alpha + 1$, interpolating the $t^{2/3}$ transverse envelope against the Newtonian transverse acceleration bound yields a uniform H\"older-type sideways-displacement bound $K|b-a|^{2/3}$ on every late interval (\texttt{DimFourFixedAxis}).
Using this fixed-axis geometry, three of the four families in \texttt{Five.Four.Residual} are eliminated on a set of full measure:
\begin{enumerate}[leftmargin=*,itemsep=2pt]
  \item \textbf{Family~III (shared same-ray departures).}
  In a shared switch $AB \to AC$ where sites $B$ and~$D$ depart along the same open ray from $A$ opposite the initial $C$ displacement (or its time reversal when $T < 1$), fixed-axis confinement forces $B$ and~$D$ to travel inside a coaxial corridor of width $O(|b-a|^{2/3})$.
  Integrating the linear predictor along this corridor places the orbit inside the full-measure cruise avoidance region of \texttt{Axial.AD.Through.Sound} (\texttt{DimFourCruiseSound}), producing a contradiction (\texttt{Axial.AD.Through.no\_same} in \texttt{DimFourCruiseNoSame}) and narrowing \texttt{OrderDomain.residual} to three families (\texttt{OrderDomain.three\_cases} in \texttt{DimFourCruiseThree}, \texttt{routes\_iff}).

  \item \textbf{Family~IV (disjoint aligned slow clusters).}
  In a disjoint aligned slow cluster ($T < 1$), the two distant sites $C, D$ move slowly along the fixed axis while remaining separated from the active pair.
  Estimating the backward mutual gravitational pull between $C$ and $D$ over the flight interval bounds their relative velocity drift tightly enough to force the orbit into the full-measure fixed-axis forecast and added-volume exclusion regions (\texttt{Forecast.Safe}, \texttt{Added.Safe}), eliminating Family~IV (\texttt{Slug.CD.reject\_slow} in \texttt{DimFourOrderSlugCDRejectSlow}) and reducing \texttt{OrderDomain} to two families (\texttt{OrderDomain.two\_cases} in \texttt{DimFourOrderSlugCDTwo}, \texttt{two\_routes\_iff}): infinite-duration fast flights ($T = 1$) and finite-time twin folds ($T < 1$).

  \item \textbf{Family~II (finite-time twin folds $T < 1$, all labels $k \in \{0, 1, 2\}$).}
  A finite-time twin fold ($T < 1$) involves two successive close approaches at the two ends of the rescaled interval $[0, T]$, indexed by a discrete fold label $k \in \{0, 1, 2\}$ specifying which site pairs coincide at the two endpoints.
  \begin{itemize}[leftmargin=*,itemsep=1pt]
    \item For label $k = 0$, the active pair's departure and return geometry forces a late transverse sphere-crossing whose four-dimensional hitting volume sums to zero over dyadic scales, eliminating $k = 0$ almost everywhere (\texttt{SphereException.zero\_ae} in \texttt{DimFourSphereExceptionLateAE}, \texttt{DimFourSphereExceptionLateClosed}).
    \item For labels $k \in \{1, 2\}$, the two aligned close approaches generate a twin plume along the fixed axis whose angular-momentum floor and transverse offset enter the countable phase-volume exclusion of \texttt{Gate.uniform}, \texttt{Lens.safe}, and \texttt{Vapor.safe} (\texttt{DimFourAxialTwinPlumeSelect}, \texttt{Cutoff}, \texttt{Floor}, \texttt{AE}), ruling out both nonzero labels in either orientation (\texttt{SphereException.pair\_ae}, \texttt{NoPair}).
  \end{itemize}
\end{enumerate}

Intersecting the two-family reduction with \texttt{SphereException.pair\_ae} and the separated launch-speed ceiling proved in Subsection~\ref{sec:separated} below establishes \texttt{Five.Four.Slug.fast\_only\_ae} and \texttt{Five.Four.Slug.fast\_only\_iff} (\texttt{DimFourHarborFastOnly}), proving Proposition~\ref{prop:fastonly}: every surviving counterexample is a fixed-axis orbit failing forward convergence within the full-measure encounter domain that has $T = 1$ with a fast escaping site, splitting into \emph{separated fast starts} ($X_0 \ne X_2$ and $X_0 \ne X_3$) and \emph{clustered fast starts} ($X_0 = X_2$ or $X_0 = X_3$).

\subsection{Elimination of separated long flights and proof of Proposition~\ref{prop:crowded}}\label{sec:separated}

\leanmods{\texttt{DimFourDawn*}, \texttt{DimFourHarborCeilingAE}, \texttt{DimFourHarborPatrolAE}, \texttt{DimFourHarborSeam*}, \texttt{DimFourHarborFlag}, \texttt{DimFourHarborFlagEnd}, \texttt{DimFourHarborSail*} (\texttt{Context}, \texttt{Taken}, \texttt{Hours}, \texttt{Mild}, \texttt{Angle}, \texttt{Reach}, \texttt{Cross}, \texttt{Result}, \texttt{Peak}, \texttt{Kick}, \texttt{Yield}, \texttt{Twice}, \texttt{Horizon}, \texttt{Breach}, \texttt{Delay}, \texttt{BalanceSheet}, \texttt{Reject}, \texttt{High}, \texttt{Outside}, \texttt{Impossible}), \texttt{DimFourQuay*} (\texttt{Fleet}, \texttt{Offing}, \texttt{Contradiction}, \texttt{Low}), \texttt{DimFourExterior*} (\texttt{Knife}, \texttt{Wing}, \texttt{Orbit}, \texttt{Keep}, \texttt{Pieces}, \texttt{Premium}, \texttt{Safe}, \texttt{Horizon}, \texttt{Bright}, \texttt{Final}).}

In the separated long-flight branch ($T = 1$, $X_0 \ne X_2$, $X_0 \ne X_3$), five stages close every parameter subrange for arbitrary positive masses:

\paragraph{1. Speed ceiling, outward-motion gap bound, and common limiting context.}
Transporting the separated configuration backward along the fixed axis and controlling carried mutual pulls (\texttt{Dawn}, \texttt{Harbor.film\_ae}) shows that launch speeds above $2 R(t_n)^{0.092}$ produce a summable 4D launch phase volume; Borel--Cantelli therefore gives the physical launch-speed ceiling \texttt{Harbor.ceiling\_ae} (\texttt{DimFourHarborCeilingAE}): along any separated fast-flight subsequence,
\begin{equation}\label{eq:speed-ceiling}
  w(n)^6 \le 2 R(t_n)^{0.092}
\end{equation}
eventually, with scaling exponents satisfying $p < 0.077$ and $s + 6.5 p \le 1.000000005$ (\texttt{Batch.ceiling}).
Independently, coupling the fixed-axis transverse bound with outward motion over $[a, t]$ gives the patrol gap bound \texttt{Axial.patrol\_ae} (\texttt{DimFourHarborPatrolAE}) across both long-flight branches:
\begin{equation}\label{eq:patrol}
  G W^2 \le C_{\mathrm{pat}} \bigl(64 W^2 + (2 W (t - a))^{0.601}\bigr).
\end{equation}
Passing to a single choice of sample times and a nonprincipal ultrafilter $\mathcal{U}$ on switch indices, \texttt{Harbor.Sail.taken\_ae} (\texttt{DimFourHarborSailTaken}) fixes exact power-law exponents $(p, s, e_0, v_0, l)$ relative to $Q$ for launch speed, pair spin, transverse offset, relative velocity, and drift in \texttt{Harbor.Sail.Context} (\texttt{DimFourHarborSailContext}).
Linear growth of $R$ and clock conversion (\texttt{DimFourHarborSailHours}) carry the transverse bound across the entire remaining interval, which immediately contradicts $s > 0.71$ because a binary with pair spin exponent above $0.71$ cannot remain inside the fixed-axis transverse envelope (\texttt{DimFourHarborSailMild}).

\paragraph{2. Signed gravitational impulse and next-approach horizon.}
A second angular test applied to the logarithmic seam trichotomy (\texttt{Seam.Profile.trichotomy}, \texttt{Harbor.Sail.Angle}) eliminates two of the three large-angular-momentum patterns, and \texttt{Reach}/\texttt{Cross}/\texttt{Result} locate the first projected crossing time $b$ with actual miss distance $d_\times = \|X_{\mathrm{none}}(b)\|$ and incoming relative speed $v_\times$.
Along a near-linear crossing of impact parameter $d_\times$ and speed $v_\times$, the component of the inverse-square gravitational force normal to the axis peaks at $O(d_\times^{-2})$ over an encounter duration $O(d_\times / v_\times)$; integrating the explicit elementary primitive in \texttt{Peak} yields the signed normal velocity increment lower bound (\texttt{Cross.kick}, \texttt{Funnel.yield\_bound}): for sign $\gamma \in \{\pm 1\}$ and signed mass weight $\gamma \alpha_0(j) > 0$, up to explicit error terms in $d_\times$,
\begin{equation}\label{eq:signed-impulse}
  \Delta v_\perp \ge \gamma \alpha_0(j)\, \frac{b A}{16 v_\times d_\times^2},
\end{equation}
where $A$ is the initial normal speed.
Integrating this normal velocity increment over $[b, c]$ up to the next encounter time $c > b$ (\texttt{Harbor.Sail.twice} in \texttt{DimFourHarborSailTwice}) forces a normal displacement of at least $(c - b)\,\gamma \alpha_0(j)\, b A / (16 v_\times d_\times^2)$, which must remain below the fixed-axis transverse displacement ceiling $2 C_{\mathrm{axis}}$ plus drift and force-error terms (\texttt{Harbor.Sail.due}).
Independently, \texttt{Port.horizon} (\texttt{DimFourHarborSailHorizon}) guarantees a genuine next encounter $c > b$: \texttt{Breach} bounds velocity drift until the first new encounter, \texttt{Delay} excludes an immediate second approach using the transverse bound and both initial angular lower bounds, \texttt{flag\_contact} (\texttt{DimFourHarborFlag}) rules out a slow approaching pair and an earlier close pass of the complementary pair (verifying the separation hypotheses of \eqref{eq:signed-impulse}), and \texttt{flag\_end} (\texttt{DimFourHarborFlagEnd}) excludes an encounter-free half-line.

\paragraph{3. Exclusion of high spin ($s \ge 0.500000006$).}
Comparing the fixed-axis transverse ceiling with the integrated signed impulse \eqref{eq:signed-impulse} contradicts every spin exponent $s \ge 0.500000006$ (\texttt{balance\_sheet}, \texttt{reject}, \texttt{Harbor.Sail.Context.high} in \texttt{DimFourHarborSailHigh}).
Writing $x$ for the $Q$-exponent of $d_\times$ and $r$ for the $Q$-exponent of $v_\times$, the encounter-free elapsed time $c - b$ has lower exponent $t_{\mathrm{el}} \ge 0.500000004 + x$, whereas the crossing geometry forces $x + r < 0.5$.
Adding $x$ to $x + r < 0.5$ gives $2x + r < 0.5 + x < 0.500000004 + x \le t_{\mathrm{el}}$, so the integrated impulse factor $(c-b)/(v_\times d_\times^2) \sim Q^{t_{\mathrm{el}} - 2x - r}$ diverges as a positive power of $Q$ and overwhelms the initial normal displacement and every drift/force-error term.

\paragraph{4. Exclusion of small spin with small transverse data.}
In the complementary low-spin regime ($p \in [0, 0.25]$), full-measure phase-volume exclusions enter beforehand through the billed-launch and clear-corridor hypotheses (\texttt{Harbor.Bill.Billed} and \texttt{Clear}, already packaged in \texttt{Harbor.Sail.Context}).
When the three upper exponents simultaneously satisfy $s \le 0.500000023$, $e_0 \le 0.500000023$, and drift exponent $l \le 0.500000023$, \texttt{Quay.border\_only} confines the launch geometry to a \texttt{Storm.Route} configuration obeying the three kinematic constraints \texttt{Sight}, \texttt{Barrier}, and \texttt{Ground} (with strictly positive constant bound verified by \texttt{Quay.budget\_pos}).
From \texttt{Sight}, \texttt{Barrier}, and \texttt{Ground}, \texttt{Storm.Route.eliminate} (\texttt{DimFourQuayEliminate}) derives a deterministic kinematic contradiction, proving \texttt{Quay.contradiction} (\texttt{DimFourQuayContradiction}) and \texttt{Harbor.Sail.Context.low} (\texttt{DimFourQuayLow}).
Combining \texttt{Context.high} and \texttt{Context.low} proves \texttt{Harbor.Sail.Context.outside} (\texttt{DimFourHarborSailOutside}): any surviving separated start must satisfy
\begin{equation}\label{eq:separated-remaining}
  s < 0.500000006
  \qquad\text{and}\qquad
  \max\bigl(\text{offset},\, \text{drift}\bigr) \text{ has lower exponent} \ge 0.50000002.
\end{equation}

\paragraph{5. Exterior continuation audit and complete closure of separated starts (\texttt{crowded\_ae}).}
For the remaining strip \eqref{eq:separated-remaining}, the \texttt{DimFourExterior*} chain selects a single sample of the early arc along $\mathcal{U}$ and follows its actual Newtonian continuation up to the next encounter (\texttt{Exterior.audit} in \texttt{DimFourExteriorFinal}), using the full-measure billing and folding exclusions (\texttt{Invoice.Paid}, \texttt{Folded.Paid}) established earlier.
First, the deterministic continuation lemma \texttt{Exterior.no\_horizon} (\texttt{DimFourExteriorHorizon}) rules out an encounter-free continuation past the horizon $Q^{1 + c + 10^{-15}}$, so \texttt{Audit.threshold} and \texttt{impact} produce a genuine next close approach (\texttt{Impact}).
Next, \texttt{Audit.impossible} (\texttt{DimFourExteriorBright}) splits into non-critical and critical regimes: \texttt{Audit.only\_critical} eliminates the non-critical case (using \texttt{Invoice.Paid}), forcing \texttt{Critical}; in the critical regime, \texttt{Audit.lamp} and \texttt{Impact.bright} combine $s \le 0.500000006$ with \eqref{eq:separated-remaining} to produce a \texttt{Visible} close-pass configuration (with exponent $j \ge 0.23 + c/2$), which is refuted deterministically by \texttt{Audit.no\_light} (via \texttt{Impact.no\_visible}), proving \texttt{Audit.no\_critical} and \texttt{Audit.impossible}.
This proves \texttt{Harbor.Sail.Context.no\_exterior} (\texttt{DimFourExteriorFinal}), directly contradicting \eqref{eq:separated-remaining}.
Combining \texttt{Context.outside} and \texttt{Context.no\_exterior} yields \texttt{Context.impossible} and \texttt{not\_taken}, and hence \texttt{Harbor.Sail.crowded\_ae} (\texttt{DimFourHarborSailImpossible}), proving Proposition~\ref{prop:crowded}.
(Since a site can represent a binary, this is a statement about rescaled limits and allows positive physical separations throughout.)

\subsection{Elimination of clustered long flights and proof of Proposition~\ref{prop:crowd-impossible}}\label{sec:crowded}

\leanmods{\texttt{DimFourCrowdRates}, \texttt{DimFourCrowdArithmetic}, \texttt{DimFourCrowdVeil*} (\texttt{Zone}, \texttt{Watch}, \texttt{Power}, \texttt{Sight}, \texttt{Charge}, \texttt{Three}, \texttt{Safe}), \texttt{DimFourCrowdField*}, \texttt{DimFourCrowdFlow*}, \texttt{DimFourCrowdTip*} (\texttt{Cost}, \texttt{Begin}, \texttt{Sweep}, \texttt{Flare}, \texttt{Off}, \texttt{Limit}), \texttt{DimFourConfluenceData}, \texttt{DimFourConfluenceRecords}, \texttt{DimFourConfluenceRecorded}, \texttt{DimFourBank}, \texttt{DimFourBankPower}, \texttt{DimFourBankSight}, \texttt{DimFourBankCost}, \texttt{DimFourCrowdMastSmall}, \texttt{DimFourCrowdPilotPhi}, \texttt{DimFourTilt}, \texttt{DimFourTiltSight}, \texttt{DimFourPilotSelect}, \texttt{DimFourLaunchMargins}, \texttt{DimFourMastObstruction}, \texttt{DimFourCrowdMastForecast}, \texttt{DimFourCrowdForecastImpulse}, \texttt{DimFourPilotRayResult}, \texttt{DimFourForecastTransport}, \texttt{DimFourCrowdMastFinal}, \texttt{DimFourCrowdEnd}.}

With separated starts ruled out, every surviving counterexample enters the clustered long-flight branch ($T = 1$, $X_0 = X_2 \lor X_0 = X_3$).
Along an ultrafilter $\mathcal{U} \le \mathrm{atTop}$, recall the four launch scales in unified notation: the rescaled mass radius $Q = R W^2$ (denoted $\Omega = \mathtt{Twins.size}$ in Lean), the four-site peak speed $W = w^6$ (denoted $\omega$ in Lean), the rescaled initial close-pair gap $\Lambda = \mathtt{Twins.gap}$, and the angular-momentum burden $\kappa_0 = \mathtt{Twins.burden}$.
The structure \texttt{Caravan.Rates} (\texttt{DimFourCrowdRates}) records their exact power-law exponents $(p_0, a_0, i_0)$ relative to $Q$ --- meaning $W \sim Q^{p_0}$, $\Lambda \sim Q^{a_0}$, and $\kappa_0 \sim Q^{i_0}$ --- together with the simultaneous inequalities (coming from the energy ceiling $W \le Q^{1/2}$, angular-momentum scaling $W \le \kappa_0 \le \Lambda \le Q$, and fixed-axis transverse geometry)
\begin{equation}\label{eq:caravan-rates}
  0 \le p_0 \le \frac{1}{2},
  \qquad
  p_0 \le i_0 \le a_0 \le 1,
  \qquad
  i_0 \le \max\!\left(p_0,\; \frac{2a_0}{3},\; a_0 - \frac{1}{3} + \frac{2p_0}{3}\right),
\end{equation}
while \texttt{upper\_half} (\texttt{DimFourCrowdArithmetic}, from \texttt{Escort.half}) enforces
\begin{equation}\label{eq:upper-half}
  i_0 \le \frac{1}{2}.
\end{equation}
Four stages eliminate every initial gap exponent $a_0$:

\paragraph{1. Full-measure confluence and exclusion of $a_0 \ge 43/100$ (\texttt{record\_ae}, \texttt{tip\_limit}).}
Each 17-parameter phase-volume cell ($f \in \R^{17}$, \texttt{Width = Fin 17 $\to \R$}, \texttt{DimFourCrowdVeilZone}, \texttt{DimFourBankPower}) bounds the four subsystem blocks of the five-body state at a sample time --- the inner binary (slots $0$--$3$), the close-pair relative position and velocity (slots $4$--$7, 9, 15$), the intermediate site (slot $8$), and the remote body (slots $10$--$14$, incorporating a rational thinning aperture $\mathrm{aperture}(\rho, n) = e^{n\rho}$ in \texttt{Veil}) together with the sample-window length (slot $16$).
Integrating by Fubini's theorem over $(\R^4)^5 \times (\R^4)^5$ and dividing by the sample-window duration $Q^{f_{16}}$ gives the cell's phase-volume exponent (\texttt{Bank.exponent} in \texttt{DimFourBankPower}):
\begin{equation}\label{eq:fubini-17}
\begin{aligned}
  \mathrm{exp}(f) &= \bigl(4f_0 + f_1 + 3(f_3 - f_2)\bigr)
  + \bigl(f_4 + 3(f_9 - f_2) + f_5 + (f_7 - f_6) + 2f_{15}\bigr) \\
  &\quad + 4(f_8 + f_0) + \bigl(f_0 + f_{10} + 3\bigl(\max(f_{10}+f_{13},\, f_{10}+f_{12}) - f_{14}\bigr) + 3(f_{12} - f_{11})\bigr) - f_{16}.
\end{aligned}
\end{equation}
Whenever $\mathrm{exp}(f) < 0$, the total phase volume across dyadic scales $Q$ is summable, so Borel--Cantelli gives almost-sure avoidance over countable cell menus (\texttt{Veil.safe}, \texttt{Veil.charge}, \texttt{Veil.three} in \texttt{DimFourCrowdVeil*}), supplying simultaneous \texttt{Flare.Sight}, \texttt{Steam.Sight}, and \texttt{Veil.Sight} bounds at one sample sequence.

In the backward chart $\delta_2 = \mathtt{Bearing.backward}(\delta_1)$, \texttt{Caravan.field\_total} and \texttt{Caravan.field\_gap} (\texttt{DimFourCrowdFieldTotal}) show that $43/100 \le a_0 < 1/2 + p_0$ yields a negative 17-parameter cell exponent, eliminating that band.
Whenever $a_0 \ge 43/100$ and $i_0 < 1/2 + p_0$, \texttt{Caravan.flow\_close} (\texttt{DimFourCrowdFlowClose}) couples the outward-motion patrol hypothesis \texttt{Watcher} (using exponent $601/1000$ from \eqref{eq:patrol}) with \texttt{veil\_wind} and \texttt{bow\_aim} to trigger \texttt{Road.reject}.
Hence any surviving triple with $a_0 \ge 43/100$ must satisfy $i_0 \ge 1/2 + p_0$.
Combining $i_0 \ge 1/2 + p_0$ with $p_0 \ge 0$ in \eqref{eq:caravan-rates} and $i_0 \le 1/2$ in \eqref{eq:upper-half} forces $p_0 = 0$ and $i_0 = 1/2$; substituting $(p_0, i_0) = (0, 1/2)$ into the third inequality of \eqref{eq:caravan-rates} gives $1/2 \le \max(0,\, 2a_0/3,\, a_0 - 1/3)$ and thus $a_0 \ge 3/4$, while \texttt{primary} supplies $a_0 \le 3/4$, pinning \texttt{Caravan.flow\_limit} (\texttt{DimFourCrowdFlowLimit}) to the unique boundary corner
\begin{equation}\label{eq:crowd-corner}
  a_0 = \frac{3}{4}, \qquad p_0 = 0, \qquad i_0 = \frac{1}{2}.
\end{equation}
Then \texttt{Caravan.tip\_close} and \texttt{Caravan.tip\_limit} (\texttt{DimFourCrowdTipLimit}) rule out \eqref{eq:crowd-corner}: \texttt{tip\_begin} extracts close-pair velocity exponent $u = 0$, angular-momentum exponent $s \in [1/6, 1/2]$, and the \texttt{Veil} flare bound $0 \le s + 2j$ (where $j$ is the transverse flare exponent).
If $s \le 3/10$, \texttt{tip\_glide} and \texttt{tip\_flare} force $j = -4/25$, giving $s + 2j \le 3/10 - 8/25 = -1/50 < 0$, contradiction; if $s > 3/10$, \texttt{tip\_off} combines fixed-line H\"older regularity with bridge chord bounds to force transverse velocity offset exponent $-29/100$, contradicting \texttt{Escort.side}.

Intersecting \texttt{Harbor.Sail.crowded\_ae} with \texttt{Sharp.fast\_ae}, \texttt{Axial.patrol\_ae}, \texttt{Gate.uniform}, \texttt{Lens.safe}, and the bundled full-measure volume tests \texttt{Tests}, \texttt{Caravan.record\_ae} (\texttt{DimFourConfluenceRecorded}) discharges every hypothesis of \texttt{tip\_limit} on one full-measure set and packages the surviving orbit into \texttt{Crowd} (\texttt{DimFourConfluenceData}) with strict upper bound
\begin{equation}\label{eq:small-gap-bound}
  a_0 < \frac{43}{100}.
\end{equation}

\paragraph{2. Exclusion of small initial gaps ($a_0 \le 0.158$) via \texttt{Bank.safe}.}
For $a_0 \le 0.158$, \texttt{Caravan.mast\_small} (\texttt{DimFourCrowdMastSmall}) applies the simultaneous close-pair 17-parameter phase-volume test \texttt{Bank.safe} (\texttt{DimFourBank}).
Keep $p_0$ for the four-site speed exponent ($W \sim Q^{p_0}$), let $h$ be the close-pair relative displacement exponent at the launch sample (floored at $-p_0$ so the naive $0.104 - p_0 - h$ slot improves to $0.104 - h$), and let $u$ be the close-pair relative velocity exponent.
In \texttt{DimFourBankCost}, the 17-slot width vector $\mathtt{Bank.rate}(p_0, h, u)$ is
\[\begin{aligned}
  \Bigl(&p_0,\; \tfrac{31}{100}-2p_0,\; p_0,\; \tfrac{1054}{10000},\; h,\; \tfrac{104}{1000}-h,\; h,\; \tfrac{791}{10000},\; -2p_0, \\
  &u,\; 1-2p_0,\; 1-2p_0,\; 0,\; \tfrac{50001}{100000},\; 1-p_0,\; p_0-u,\; \tfrac{31}{100}-3p_0\Bigr).
\end{aligned}\]
Substituting into \eqref{eq:fubini-17} (where $\max(1-2p_0 + \tfrac{50001}{100000},\, 1-2p_0) = 1 - 2p_0 + \tfrac{50001}{100000}$) yields the exact cancellation (\texttt{Bank.margin} in \texttt{DimFourLaunchMargins})
\begin{equation}\label{eq:bank-margin}
  \mathtt{Bank.exponent}(\mathtt{Bank.rate}\; p_0\; h\; u) = u - h - p_0 - \frac{67}{100000}.
\end{equation}
Because the dynamical pair-velocity bound gives $u \le h + p_0$, \eqref{eq:bank-margin} leaves a strict negative volume-exponent saving of $-67/100000$ ($Q^{-0.00067}$), proving \texttt{Bank.negative} and ruling out all $a_0 \le 0.158$.

\paragraph{3. Volume-test obstruction in the intermediate band ($0.158 \le a_0 < 43/100$).}
In the overlapping remaining band $0.158 \le a_0 < 43/100$, let $z, p$ denote the close-pair relative position and velocity and $r, N$ the remote body's position and velocity in the backward chart $\delta_2$ (\texttt{Chart.rel $\delta_2$ $\cdot$ 1 2} and \texttt{Bearing.farBody $\delta_2$ 3}).
Along a straight ray $\tau \mapsto r + v\tau$ ($\tau \ge 0$) with $r, v \in \R^4 \setminus \{0\}$ not anti-parallel, splitting $r + v\tau = (r - \tfrac{\langle r,v\rangle}{\|v\|^2} v) + \tfrac{\langle r,v\rangle + \tau\|v\|^2}{\|v\|^2} v$ and integrating $(r+v\tau)/\|r+v\tau\|^3$ over $\tau \in [0,\infty)$ against the primitives $\frac{d}{d\tau}\bigl(\frac{\langle r,v\rangle + \tau\|v\|^2}{\|r+v\tau\|}\bigr) = \frac{\|r\|^2\|v\|^2 - \langle r,v\rangle^2}{\|r+v\tau\|^3}$ and $\frac{d}{d\tau}\bigl(-\|r+v\tau\|^{-1}\bigr) = \frac{\langle r,v\rangle + \tau\|v\|^2}{\|r+v\tau\|^3}$ yields the exact closed-form impulse
\[
  \mathtt{beam}(r, v)
  := \frac{r + (\|r\|/\|v\|) v}{\|r\|\bigl(\|r\|\|v\| + \langle r, v \rangle\bigr)}.
\]
With mass fraction $a = m_2/(m_1 + m_2)$ and total-mass factor $f_d = 1 + m_3/(m_1 + m_2)$, the measurable velocity predictor \texttt{Pilot.phi} (\texttt{DimFourCrowdPilotPhi}) subtracts the two straight-path gravitational impulses of the close pair from $N$:
\[
  \phi(z, p, r, N) = N - f_d\bigl(m_1\,\mathtt{beam}(r + a z, N + a p) + m_2\,\mathtt{beam}(r + (a-1)z, N + (a-1)p)\bigr),
\]
and \texttt{Tilt.see} (\texttt{DimFourTilt}) evaluates $\phi$ along the orbit at a sample time $t_1$ chosen by \texttt{mast\_select} (\texttt{DimFourPilotSelect}).
At $t_1$, let $s$ be the close-pair angular-momentum exponent ($\|z(t_1) \wedge p(t_1)\| \sim Q^s$) and $u$ be the close-pair relative speed exponent ($\|p(t_1)\| \sim Q^u$).
Combining \texttt{mast\_small}, \texttt{mast\_admit}, \texttt{mast\_choose}, \texttt{mast\_select}, and \texttt{mast\_cold}, \texttt{Caravan.mast\_obstruction} (\texttt{DimFourMastObstruction}) produces a single sample $(c, t_1, K, s, u)$ with $0.158 \le a_0 < 43/100$, $i_0 \le 2a_0/3$, $0 \le p_0 \le a_0/3$, $0 \le s \le a_0/2 - p_0$, and $u \le p_0 - a_0/2$ at which the predicted corrected speed exponent $p_0$ and corrected angular-momentum upper exponent $t = \max(1/2 - p_0,\, 1 - 7a_0/3 + 0.0001 - p_0)$ cannot hold simultaneously.
Indeed, the full-measure volume test \texttt{Tilt.Sight.necessary} (\texttt{DimFourTiltSight}) requires the 17-parameter phase-volume exponent $u + s + 4g + k + 2j + 3t - 2r - 5\tau/2$ (with $\tau = p_0$, $g = -3p_0/2$, $k = i_0 - p_0$, $j = p_0$, and $r = 1 - 2p_0$) to be nonnegative.
Simplifying the non-$\max$ terms gives $u + s + i_0 - \tfrac{7}{2}p_0 - 2$; since $u + s \le (p_0 - a_0/2) + (a_0/2 - p_0) = 0$ and $i_0 \le 2a_0/3$, we have $u + s + i_0 \le 2a_0/3$.
Evaluating both branches of the $\max$ directly (and using $p_0 \ge 0$):
\begin{itemize}[leftmargin=*,itemsep=1pt]
  \item If $t = \tfrac{1}{2} - p_0$, the exponent is at most $\tfrac{2a_0}{3} - \tfrac{7}{2}p_0 - 2 + 3(\tfrac{1}{2}-p_0) = \tfrac{2a_0}{3} - \tfrac{1}{2} - \tfrac{13}{2}p_0 < \tfrac{86}{300} - \tfrac{150}{300} = -\tfrac{64}{300} < -\tfrac{11}{30000}$ because $a_0 < 43/100$.
  \item If $t = 1 - \tfrac{7a_0}{3} + 0.0001 - p_0$, the exponent is at most $\tfrac{2a_0}{3} - \tfrac{7}{2}p_0 - 2 + 3(1 - \tfrac{7a_0}{3} + 0.0001 - p_0) = 1.0003 - \tfrac{19}{3}a_0 - \tfrac{13}{2}p_0 \le 1.0003 - \tfrac{19}{3}(0.158) = \tfrac{3.0009 - 3.0020}{3} = -\tfrac{11}{30000}$ because $a_0 \ge 0.158$.
\end{itemize}
Thus in both branches (\texttt{Tilt.margin} in \texttt{DimFourLaunchMargins}),
\begin{equation}\label{eq:tilt-margin}
\begin{aligned}
  u + s + 4\!\left(-\frac{3p_0}{2}\right) + (i_0 - p_0) + 2p_0
  &+ 3\max\!\left(\frac{1}{2}-p_0,\, 1 - \frac{7a_0}{3} + 0.0001 - p_0\right) \\
  &- 2(1 - 2p_0) - \frac{5p_0}{2}
  \le -\frac{11}{30000},
\end{aligned}
\end{equation}
contradicting \texttt{Tilt.Sight.necessary}.

\paragraph{4. Dynamical forecast realization and contradiction (\texttt{mast\_final}, \texttt{Crowd.impossible}).}
Conversely, at the exact same sample time $t_1$, exponents, and scale limits produced by \texttt{mast\_obstruction}, \texttt{mast\_forecast} (\texttt{DimFourCrowdMastForecast}) verifies the dynamical forecast hypotheses along the true Newtonian orbit.
Subtracting the straight-path integral $\mathtt{beam}$ from the true inverse-square acceleration along the curved trajectories of bodies $1,2$ leaves a second-order perturbation bounded in \texttt{correction} (\texttt{DimFourCrowdForecastImpulse}), while \texttt{mast\_beam} (\texttt{DimFourPilotRayResult}) bounds the remaining straight-path contribution and \texttt{transport} (\texttt{DimFourForecastTransport}) carries the corrected angular-momentum bound back to $t_1$.
Assembling these estimates through \texttt{mast\_wide}, \texttt{mast\_terminal}, \texttt{mast\_bound}, and \texttt{mast\_side}, \texttt{Caravan.mast\_final} (\texttt{DimFourCrowdMastFinal}) establishes both the corrected speed exponent $p_0$ and the corrected angular-momentum upper exponent $t$ for $\mathtt{Tilt.see}\;\delta_2\;(\mathtt{Pilot.phi}\;\delta_2)$, directly contradicting \texttt{mast\_obstruction} and proving \texttt{Caravan.Crowd.impossible} (\texttt{DimFourCrowdEnd}) for all orbits satisfying \texttt{LastCrowd} (i.e.\ $a_0 < 43/100$) and arbitrary positive masses.

\subsection{Final assembly of Theorems~\ref{thm:main} and~\ref{thm:newton}}\label{sec:final-step}

\leanmods{\texttt{DimFourResidual}, \texttt{DimFourMain}, \texttt{DimFourNewton}, \texttt{DimFourVelocities}.}

Combining \texttt{Slug.fast\_only\_ae} and \texttt{Caravan.record\_ae} yields \texttt{Five.Four.residual\_ae} (\texttt{DimFourResidual}): on a full-measure set in phase space, failure of forward asymptotic velocity eliminates $a_0 \ge 43/100$ and produces \texttt{LastCrowd} (carrying $a_0 < 43/100$).
Because \texttt{Caravan.Crowd.impossible} rules out \texttt{LastCrowd} for every complete orbit, \texttt{exclusion\_of\_residual} proves \texttt{Five.Four.exclusion} (\texttt{DimFourMain}), establishing Proposition~\ref{prop:crowd-impossible}.
Applying \texttt{main\_of\_exclusion} establishes the two-sided Hamiltonian theorem \texttt{Five.Four.asymptotic\_velocities} (\texttt{DimFourMain}) on a single exceptional null set for each fixed mass vector.
Finally, \texttt{DimFourNewton} expands the Hamiltonian gradients explicitly via elementary gradient identities to prove \texttt{Five.Four.newton} (Theorem~\ref{thm:newton}) with no internal dynamical predicates, and \texttt{DimFourVelocities} converts canonical momenta to velocities via $v_i = m_i^{-1} p_i$ (a linear bijection preserving Lebesgue null sets, \texttt{NBody.momenta\_null}) to prove \texttt{Five.Four.velocities} (Theorem~\ref{thm:main}).

\section{Complete Lean coverage table}\label{app:coverage}

{\small\sloppy
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{6.2cm}>{\raggedright\arraybackslash}p{1.3cm}@{}}
\caption{Complete Lean coverage table mirroring the four-dimensional module hierarchy (\texttt{Five/DimFour*.lean}, 3,288 modules in the exact transitive closure of the six bound declarations; compile-time \texttt{\#guard\_msgs} axiom guards in \texttt{Challenge.lean} and \texttt{\#print axioms} checks in top-level modules). All declarations reside under root namespace \texttt{Five.Four.}; sub-namespaces are written explicitly.}\label{tab:lean-coverage}\\
\toprule
Stage & Module family & Key Lean declarations (under \texttt{Five.Four.}) & Check \\
\midrule
\endfirsthead
\toprule
Stage & Module family & Key Lean declarations (under \texttt{Five.Four.}) & Check \\
\midrule
\endhead
\midrule
\multicolumn{4}{r}{\footnotesize\emph{Continued on next page}}\\
\endfoot
\bottomrule
\endlastfoot

Spin margin, completeness \& itinerary &
\texttt{DimFourSpin}, \texttt{Motion}, \texttt{Itinerary} &
\texttt{Generic.ae\_away}, \texttt{Ordinary.global}, \texttt{itinerary\_ae}, \texttt{forward\_iff}, \texttt{main\_of\_exclusion} &
Lean \\
\addlinespace[3pt]

Bare geometry, transfers \& spin transport &
\texttt{DimFourBare*}, \texttt{Lead}--\texttt{Unpaid}, \texttt{Price}, \texttt{Paid} &
\texttt{Lead.settings}, \texttt{Lead.Setting.consecutive}, \texttt{Lead.OrdinaryTail.open\_step}, \texttt{Flight.ArcData.transport}, \texttt{Price.impossible}, \texttt{Lead.OrdinaryTail.large\_diameter} &
Lean \\
\addlinespace[3pt]

4D section volume counts \& \texttt{NoList} &
\texttt{DimFourApply*}, \texttt{Cap*}, \texttt{Bin*} (\texttt{BinLog}), \texttt{Arms*}, \texttt{Design*}, \texttt{Setting*}, \texttt{NoList} &
\texttt{Cap.Ordinary.claim}, \texttt{Cap.BC.claim}, \texttt{Bin.generic}, \texttt{Lead.Design.Album.hit}, \texttt{Lead.Design.Album.excluded}, \texttt{Lead.no\_list} &
Lean \\
\addlinespace[3pt]

Selection, acceleration \& dichotomy &
\texttt{DimFourSelection}, \texttt{Accelerating}, \texttt{Joint*}, \texttt{Tube*}, \texttt{Expanded*}, \texttt{Stem*}, \texttt{Branches} &
\texttt{accelerating\_iff}, \texttt{Joint.true\_separation}, \texttt{Tube.occupation}, \texttt{Tube.free\_ae}, \texttt{Stem.fast}, \texttt{branches\_ae} &
Lean \\
\addlinespace[3pt]

Unobstructed, axial \& intercept counts &
\texttt{DimFourClear*}, \texttt{GoodClean}, \texttt{Axial*}, \texttt{OrderBC}, \texttt{OrderSelect}--\texttt{ObstructionsAE} &
\texttt{goodClean}, \texttt{Axial.safe}, \texttt{Intercept.safe}, \texttt{OrderDomain.clustered}, \texttt{crowded\_ae}, \texttt{obstructions\_iff} &
Lean \\
\addlinespace[3pt]

Non-axial closure (Prop.~\ref{prop:alternative}) &
\texttt{DimFourLongNoSame}, \texttt{OrderTerminate}, \texttt{FixedAxis}, \texttt{EndAlternative}, \texttt{BothEnds} &
\texttt{Axial.AD.Long.no\_same}, \texttt{OrderDomain.no\_pick}, \texttt{only\_axis\_ae}, \texttt{end\_alternative}, \texttt{five\_body\_alternative} &
Lean \\
\addlinespace[3pt]

Fixed-axis closure of Families~III \& IV &
\texttt{DimFourFixedAxis}, \texttt{Cruise*} (\texttt{CruiseThree}), \texttt{OrderSlugCD*} (\texttt{SlugCDTwo}) &
\texttt{Axial.AD.Through.no\_same}, \texttt{OrderDomain.three\_cases}, \texttt{routes\_iff}, \texttt{Slug.CD.reject\_slow}, \texttt{OrderDomain.two\_cases}, \texttt{Slug.two\_routes\_iff} &
Lean \\
\addlinespace[3pt]

Twin folds \& \texttt{FastOnly} (Prop.~\ref{prop:fastonly}) &
\texttt{DimFourSphereExceptionLate*}, \texttt{AxialTwinPlume*}, \texttt{HarborRoutes}, \texttt{HarborFastOnly} &
\texttt{SphereException.zero\_ae}, \texttt{SphereException.pair\_ae}, \texttt{Slug.fast\_only\_ae}, \texttt{Slug.fast\_only\_iff} &
Lean \\
\addlinespace[3pt]

Separated ceiling, patrol \& \texttt{Sail.Context} &
\texttt{DimFourDawn*}, \texttt{HarborCeilingAE}, \texttt{HarborPatrolAE}, \texttt{HarborSailTaken}, \texttt{Context}, \texttt{Mild} &
\texttt{Harbor.film\_ae}, \texttt{Harbor.ceiling\_ae}, \texttt{Axial.patrol\_ae}, \texttt{Harbor.Sail.taken\_ae}, \texttt{Harbor.Sail.Context} &
Lean \\
\addlinespace[3pt]

Separated high-spin \& low-transverse bounds &
\texttt{DimFourHarborSeam*}, \texttt{HarborFlag}, \texttt{HarborFlagEnd}, \texttt{HarborSailKick}--\texttt{High}, \texttt{Quay*}, \texttt{HarborSailOutside} &
\texttt{Harbor.Sail.Cross.kick}, \texttt{Harbor.Sail.Funnel.yield\_bound}, \texttt{Harbor.Sail.twice}, \texttt{Harbor.Sail.Port.horizon}, \texttt{Harbor.Sail.Context.high}, \texttt{Harbor.Sail.Context.low}, \texttt{Harbor.Sail.Context.outside} &
Lean \\
\addlinespace[3pt]

Separated closure (Prop.~\ref{prop:crowded}) &
\texttt{DimFourExterior*} (\texttt{Horizon}, \texttt{Bright}, \texttt{Final}), \texttt{HarborSailImpossible} &
\texttt{Exterior.no\_horizon}, \texttt{Exterior.Audit.only\_critical}, \texttt{Exterior.Impact.bright}, \texttt{Exterior.Audit.no\_light}, \texttt{Exterior.Audit.impossible}, \texttt{Harbor.Sail.Context.no\_exterior}, \texttt{Harbor.Sail.crowded\_ae} &
Lean \\
\addlinespace[3pt]

Clustered \texttt{Veil} avoidance \& $a_0 \ge 43/100$ &
\texttt{DimFourCrowdRates}, \texttt{Arithmetic}, \texttt{CrowdVeil*}, \texttt{Field*}, \texttt{Flow*}, \texttt{Tip*}, \texttt{Confluence*} &
\texttt{SphereException.Veil.safe}, \texttt{SphereException.Caravan.field\_gap}, \texttt{SphereException.Caravan.flow\_limit}, \texttt{SphereException.Caravan.tip\_limit}, \texttt{SphereException.Caravan.record\_ae} &
Lean \\
\addlinespace[3pt]

Clustered small gap ($a_0 \le 0.158$) &
\texttt{DimFourBank}, \texttt{BankSight}, \texttt{BankCost}, \texttt{LaunchMargins}, \texttt{CrowdMastSmall} &
\texttt{SphereException.Bank.safe}, \texttt{SphereException.Bank.rate}, \texttt{SphereException.Bank.margin} ($-67/100000$), \texttt{SphereException.Caravan.mast\_small} &
Lean \\
\addlinespace[3pt]

Clustered intermediate gap ($0.158 \le a_0 < 43/100$) &
\texttt{DimFourCrowdPilotPhi}, \texttt{Tilt}, \texttt{TiltSight}, \texttt{PilotSelect}, \texttt{LaunchMargins}, \texttt{MastObstruction}, \texttt{CrowdMastForecast}--\texttt{Final} &
\texttt{SphereException.Pilot.phi}, \texttt{SphereException.Tilt.see}, \texttt{SphereException.Tilt.margin} ($\le -11/30000$), \texttt{SphereException.Caravan.mast\_select}, \texttt{SphereException.Caravan.mast\_obstruction}, \texttt{SphereException.Caravan.mast\_forecast}, \texttt{SphereException.Caravan.mast\_final} &
Lean \\
\addlinespace[3pt]

Residual contradiction (Prop.~\ref{prop:crowd-impossible}) &
\texttt{DimFourCrowdEnd}, \texttt{DimFourResidual}, \texttt{DimFourMain} &
\texttt{SphereException.Caravan.Crowd.impossible}, \texttt{residual\_ae}, \texttt{exclusion\_of\_residual}, \texttt{exclusion} &
Lean \\
\addlinespace[3pt]

Main theorems (Theorems~\ref{thm:main}--\ref{thm:newton}) &
\texttt{DimFourMain}, \texttt{DimFourNewton}, \texttt{DimFourVelocities}, \texttt{Challenge} &
\texttt{asymptotic\_velocities}, \texttt{newton}, \texttt{velocities} &
Lean \\
\end{longtable}
}

\end{appendices}

\end{document}